\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,booktabs,microtype,graphicx}
\usepackage[margin=26mm,top=26mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage{fancyhdr,xcolor,tikz}
\usetikzlibrary{arrows.meta}
\usepackage{hyperref}
\definecolor{navy}{HTML}{153652}
\definecolor{teal}{HTML}{006D71}
\definecolor{grey}{HTML}{546576}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdftitle={A quadratic codegree deficit for K4-minus-free triple systems},
 pdfauthor={Xidan Song},
 pdfsubject={Extremal combinatorics. DOI 10.5281/zenodo.25293438},
 pdfkeywords={hypergraphs, Turan density, minimum codegree, flag algebras}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\K}{K_4^-}

\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Dm}{\Delta_{-}}
\newcommand{\Dp}{\Delta_{+}}

\newcommand{\upperfrac}{\frac{16}{5}}
\newcommand{\pos}[1]{\left(#1\right)_{\!+}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\secname}[1]{\section{\textcolor{navy}{#1}}}
\newcommand{\step}[1]{\smallskip\noindent\textbf{#1.}\enspace}
\allowdisplaybreaks[2]
\title{A quadratic codegree deficit for \(K_4^-\)-free triple systems}
\author{Xidan Song}
\date{16 December 2026}
\begin{document}

\thispagestyle{plain}
\noindent{\sffamily\small\color{teal}EXTREMAL COMBINATORICS \hfill 16 DECEMBER 2026}\par
\vspace{4pt}\noindent{\color{teal}\rule{\linewidth}{0.65pt}}\par
\vspace{12pt}
\noindent{\color{navy}\LARGE\bfseries A quadratic codegree deficit for\\[3pt]
\(\boldsymbol{K_4^-}\)-free triple systems\par}
\vspace{10pt}
\noindent{\large\bfseries Xidan Song}\par
\vspace{2pt}
\noindent School of Computer Science, Wuhan University\par
\noindent{\small
\href{mailto:liuqingdamafen@whu.edu.cn}{\texttt{liuqingdamafen@whu.edu.cn}}
\enspace\textcolor{grey}{\textbar}\enspace
\href{https://orcid.org/0000-0003-2612-6296}{ORCID 0000-0003-2612-6296}}\par
\noindent{\small Preprint and verification files\enspace
\href{https://doi.org/10.5281/zenodo.25293438}{\texttt{10.5281/zenodo.25293438}}}\par
\vspace{3pt}
\begin{abstract}
\noindent
Let $f_n(c)$ be the largest edge density of an $n$-vertex $K_4^-$-free triple system in which every pair has at least $c(n-2)$ completions. Using the extremal and stability theorems of Balogh, Lidick\'y, Pfender and Volec, we show that the lower and upper limits of $2/7-f_n(c)$ as $n\to\infty$ both have order $c^2$ as $c\downarrow0$. More precisely, both equal $c^2\rho(c)+o(c^2)$ for a positive continuous function satisfying $\rho(c/6)=\rho(c)$. The lower bound follows from a comparison for the lower tail of the codegree distribution. A construction with two orientation probabilities gives the uniform upper bound $(16/5)c^2$. We characterize nonconstancy of $\rho$ by a strict comparison between a hard codegree bound at one parameter and a lower-tail inequality at one finite order. For the penalty inequality that would separate two specified phases, a seven-vertex certificate covers every finite system with $6e(H)/n^3\le 0.263045$. Whether $\rho$ is nonconstant remains open.
\end{abstract}
\smallskip
{\small\noindent\textbf{Keywords.} Extremal hypergraphs, minimum codegree, Tur\'an density, stability, flag algebras.\par}

\secname{The interpolation problem}
A triple system \(H\) is a simple 3-uniform hypergraph. It is \(\K\)-free if every four vertices span at most two edges. Equivalently, each link graph \(L_H(v)\), whose edges are the pairs \(xy\) with \(vxy\in H\), is triangle-free. Write \(d_H(x,y)\) for the number of completions of a pair to an edge. Denote the minimum pair and vertex degrees by \(\delta_2(H)\) and \(\delta_1(H)\), respectively.

For \(0<c<1/4\), let \(f_n(c)\) be the maximum of \(e(H)/\binom n3\) over \(n\)-vertex \(\K\)-free systems with \(\delta_2(H)\ge c(n-2)\). These systems exist for all large \(n\) by the random tournament construction. Falgas-Ravry, Pikhurko, Vaughan and Volec \cite[Problem 6.5]{FR} write \(f(c)\) for the limit. We use their limit convention when writing \(f(c)\). Our estimates apply separately to the lower and upper limits, so they do not require an existence theorem for \(f\). Throughout, the triple systems and quotient systems in our extremal statements are \(\K\)-free. Put
\[
 \Dm(c)=\liminf_{n\to\infty}\bigl(2/7-f_n(c)\bigr),\qquad
 \Dp(c)=\limsup_{n\to\infty}\bigl(2/7-f_n(c)\bigr).
\]
\begin{thm}\label{thm:main}
There is an absolute \(\kappa>0\) such that for every \(0<c<1/4\),
\begin{equation}\label{eq:main}
 \kappa c^2\ \le\ \Dm(c)\ \le\ \Dp(c)\ \le\ \upperfrac c^2 .
\end{equation}
In particular \(2/7-f(c)=\Theta(c^2)\) as \(c\downarrow0\).
\end{thm}

The exponent in the upper bound on the deficit already follows from the iterated construction of \cite[Corollary 6.6]{FR}. The main difficulty is the reverse inequality. Qualitative stability at any fixed depth does not by itself control errors through \(\log_6(1/c)+O(1)\) levels. We prove a finite estimate whose constant is independent of the depth.

Sections~\ref{sec:local}--\ref{sec:upper} prove Theorem~\ref{thm:main}. Section~\ref{sec:limits} studies the leading term along geometric sequences. Theorem~\ref{thm:dual} recovers its left limits by relaxing the hard constraint. Theorem~\ref{thm:continuous} proves continuity and a uniform expansion for general systems. Theorem~\ref{thm:cusp} gives a sharp rate on each side of a transition in a restricted family, even when neither the sizes nor the crossing edges are prescribed.

Sections~\ref{sec:cap} and~\ref{sec:witness} study the outstanding question of whether \(\rho\) is constant. Theorem~\ref{thm:cap} gives an explicit density range for a sufficient penalty bound. Theorem~\ref{thm:direct} characterizes variation by a strict comparison at a finite order, and Theorem~\ref{thm:one-order} isolates a single test for the phases \(1/24\) and \(2/21\). Appendix~\ref{sec:middle} gives a complementary reduction using stability.

\secname{A six-class template and one-vertex extensions}\label{sec:local}
Use the Frankl--F\"uredi template \cite{FF} in the labeling of \cite{BLPV},
\[
 J=\{123,125,136,145,146,234,246,256,345,356\}.
\]
Every pair has two completions, every four labels span two triples and the link \(C_r\) of \(r\), viewed on all six labels, is a 5-cycle with isolated vertex \(r\). These facts follow from the list above. They also appear in \cite[Proposition 2.8]{JPY}, with labels \(0,1,2,3,4,5\) mapped to \(1,2,3,6,4,5\), respectively.
For a partition into six classes, the \emph{template triples} use three distinct classes whose labels form an edge of \(J\). One may include these triples and any \(\K\)-free systems inside the classes. The result is \(\K\)-free by considering the multiplicities of the classes on four vertices.

\step{External inputs}
We use the following results of \cite[Theorems 1.4 and 1.5]{BLPV}. Every \(\K\)-free \(n\)-vertex system satisfies \(e(H)\le(n^3-n)/21\). Every sequence of such systems with \(e(H)=n^3/21-o(n^3)\) agrees, up to relabeling and \(o(n^3)\) edits, with the iterated balanced \(J\)-construction \(B_n\) of that paper.
In particular
\begin{equation}\label{eq:D}
 D(H):=n^3/21-e(H)\ \ge\ n/21 .
\end{equation}
We use the missing-completion argument of \cite[Lemma 7.2]{JPY} in Section~\ref{sec:split} and give its details there. We take the cited preprint theorems as inputs throughout.

\subsection{A weighted inequality on six labels}
Call a graph \(R\) on \([6]\) \emph{legal} if it is triangle-free and each edge of \(J\) contains at most one edge of \(R\). We associate to label \(i\) a number \(h_i(R)\), defined even for graphs that are not legal. If \(R-i=C_r-i\) for some \(r\ne i\), call \(i\) repairable. The graph after deletion is a four-vertex path and the isolated label \(r\). Write \(S_i\) for the two endpoints of the path and put
\begin{equation}\label{eq:h}
 h_i(R)=
 \begin{cases}
 \displaystyle\frac5{12}\left(1-\frac{|N_R(i)\cap S_i|}{2}\right),
       &\text{if \(i\) is repairable},\\[3pt]
 1/7,&\text{otherwise}.
 \end{cases}
\end{equation}
\begin{lemma}\label{lem:score}
For legal \(R\),
\[
 e(R)+\sum_{i=1}^6 h_i(R)\le 36/7.
\]
Equality holds precisely for \(C_1,\ldots,C_6\). Every other legal graph has score at most \(36/7-1/84\). Two equality graphs agreeing off one label are identical.
\end{lemma}
\begin{proof}
The neighbors of \(b\) in \(R\) are independent in \(C_b\) on the other five labels. Thus the maximum degree is at most two. Counting incidences with the ten edges of \(J\) gives \(2e(R)\le10\).

For any path \(a,b,c\) in \(R\), the labels \(a,c\) are nonadjacent in the 5-cycle of \(C_b\). Their unique common neighbor \(r\) in that cycle satisfies \(ab,bc\in C_r\). The path must continue along \(C_r\) whenever it continues in \(R\). Indeed the pair \(bc\) has exactly two nonedge completions in \(J\). One is \(a\), and the other is the next vertex of \(C_r\), since any consecutive three vertices of \(C_r\) form a nonedge of \(J\) by the four-label property. The same reasoning applies in the other direction. Hence a component containing a path of length two lies in a uniquely determined \(C_r\). In particular five edges force \(R=C_r\). Then all indices except \(r\) have zero weight and \(h_r=1/7\). Deleting one label leaves either a cycle or a path with its isolated label, so two such graphs agreeing after the deletion coincide.

With at most two edges there are no repairable indices. With three edges a repair requires a four-vertex path and two isolates. The path determines \(r\), leaving at most one possible repair. With four edges a repair requires either a five-vertex path and an isolate, or a four-vertex path and a disjoint edge. In the former case only the two endpoints can be repairable, each with weight \(5/24\). In the latter case only one endpoint of the disjoint edge can be repairable, since the path determines \(r\). Its weight is \(5/12\). Taking the larger bound gives
\[
 4+\frac57+\frac5{12}=\frac{36}{7}-\frac1{84}.
\]
This bound also covers every smaller edge count.
\end{proof}

\subsection{Uniform control of all vertices}
Relative to a six-class partition, a \emph{wrong triple} is either an absent template triple or a present triple meeting at least two classes whose label set is not an edge of \(J\). Triples within one class are never counted as wrong.

\begin{lemma}\label{lem:local}
Suppose \(n\to\infty\) and \(\delta_1(H)\ge(1/7-o(1))n^2\) for a sequence of \(\K\)-free systems. Write \(m=n/6\). There are partitions into classes of size \(m+o(m)\) for which every vertex lies in \(o(m^2)\) wrong triples and has degree at least \((1/7-o(1))m^2\) inside its class. All errors are uniform over the vertices.
\end{lemma}
\begin{proof}
Summing the degrees gives \(e(H)\ge n^3/21-o(n^3)\). Apply the stability input and start with the classes of the resulting \(B_n\).
Choose an arbitrary sequence of vertices \(v\), with no restriction on the number of edits touching \(v\). Let \(X_i\) be the original classes with \(v\) removed, so \(|X_i|=m+O(1)\). Put \(L=L_H(v)\) and \(I_i=e(L[X_i])/m^2\).

\step{Internal links}
We first prove \(I_i\le1/7+o(1)\). The balanced construction and the edit bound give \(e(H[X_i])=m^3/21+o(m^3)\). Add \(\lfloor zm\rfloor\) twins of \(v\) to \(H[X_i]\), all with link \(L[X_i]\) and no edges using two twins. Four vertices with at least two twins span at most two edges, so the result is \(\K\)-free. Applying \eqref{eq:D} and dividing by \(m^3\) gives for every fixed \(z>0\)
\[
 1/21+z\limsup I_i \ \le\ (1+z)^3/21 .
\]
Let \(z\downarrow0\).

We also need a maximum degree bound after discarding \(o(m^2)\) edges from \(L[X_i]\).
All but \(o(m)\) vertices \(y\in X_i\) have their links in \(H[X_i]\) within \(o(m^2)\) edits of the corresponding links in the balanced construction, by summing edit incidences.
The neighborhood of \(y\) in \(L[X_i]\) is independent in \(L_{H[X_i]}(y)\). Indeed two neighbors together with \(v,y\) already span two edges.

For each such typical \(y\), consider the first split within \(X_i\). Off the child containing \(y\), the ideal link contains the complete blow-up of a 5-cycle on the five other children. An independent set in the edited link occupies at most two of these children in positive limiting proportion. More explicitly, if at most \(\epsilon m^2\) pairs were changed, two consecutive children cannot each contribute more than \(\sqrt\epsilon m\) points. Repeat the argument inside the child of \(y\), then keep the entire grandchild of \(y\). The resulting bound on the independent set is
\[
 2m/6+2m/36+m/36+o(m)=(5/12+o(1))m .
\]
Removing edges incident to the exceptional vertices gives a graph \(L'_i\subseteq L[X_i]\) of maximum degree at most \((5/12+o(1))m\) with \(e(L'_i)=I_i m^2-o(m^2)\).

\step{Sampling six representatives}
Choose independent uniform \(x_i\in X_i\) and let \(ij\in R\) mean \(x_ix_j\in L\). The graph \(R\) is triangle-free. With probability \(1-o(1)\) every template triple among the representatives is present, since there are \(o(m^3)\) missing template triples. On this event \(R\) is legal by the four-vertex condition.

We claim that each internal contribution satisfies
\begin{equation}\label{eq:internal}
 I_i\le \EE h_i(R)+o(1).
\end{equation}
Fix the other five representatives. Repairability of \(i\) is now determined. If \(i\) is not repairable, the twin bound suffices. Otherwise denote by \(h(y)\) the weight obtained by taking \(x_i=y\).
For \(yy'\in L'_i\), the endpoints have disjoint neighborhoods among the other representatives since \(L\) is triangle-free. In particular their total number of neighbors in \(S_i\) is at most two. Equation~\eqref{eq:h} yields \(h(y)+h(y')\ge5/12\). Summing over \(L'_i\) gives
\[
 \frac5{12}e(L'_i)
 \ \le\ \sum_{y\in X_i}d_{L'_i}(y)h(y)
 \ \le\ (5/12+o(1))m\sum_{y\in X_i}h(y).
\]
Divide by \((5/12)m^2\) and average over the fixed representatives to obtain \eqref{eq:internal}.

\step{Recovering the class of \(v\)}
Separating pairs inside and between classes gives
\[
 36/7-o(1)\le \frac{d_H(v)}{m^2}
 =\EE e(R)+\sum_i I_i+o(1)
 \le \EE\Big(e(R)+\sum_i h_i(R)\Big)+o(1).
\]
The score is bounded even on illegal samples. The gap in Lemma~\ref{lem:score} implies that \(R=C_r\) for some \(r\) with probability \(1-o(1)\).

Replace the six representatives by independent copies one at a time. With probability \(1-o(1)\) all seven graphs are equality graphs. Consecutive ones agree off one label, hence all have the same type. The first and last samples are independent. Thus if \(p_r=\PP(R=C_r)\), then \(\sum_r p_r^2=1-o(1)\), forcing \(\max_r p_r=1-o(1)\).
Assign \(v\) this dominant type \(r=r(v)\). For each \(i\ne r\), \eqref{eq:internal} gives \(I_i=o(1)\) because \(h_i(C_r)=0\).
For distinct \(i,j\), the proportion of pairs in \(X_i\times X_j\) disagreeing with \(C_r\) is \(o(1)\).
Together these estimates control every wrong triple through \(v\) when the other vertices retain their original labels.

Since the sequence \(v\) was arbitrary, the estimates hold uniformly by taking a worst vertex. All but \(o(n)\) vertices already had \(o(m^2)\) incident errors under their original labels, by the global edit bound. Retain those labels and reassign only the exceptional vertices. The resulting additional error at each vertex is at most \(o(n)n=o(m^2)\).
At most \(5m^2+o(m^2)\) incident edges meet another class, so the internal degree is at least \((36/7-5-o(1))m^2\).
\end{proof}

\secname{A recursive inequality for the edge deficit}\label{sec:split}
\begin{prop}\label{prop:split}
There are \(a>0\) and \(N_0\) with the following property. Every \(\K\)-free \(H\) on \(n\ge N_0\) vertices admits at least one of the following operations.
\begin{enumerate}
\item Delete a vertex \(v\) with \(D(H)-D(H-v)\ge a n^2\).
\item Split into six classes \(V_i\) with \(n_i=|V_i|=m+u_i\), \(m=n/6\), \(|u_i|\le 10^{-3}m\).
Writing \(H_i=H[V_i]\), \(S=\sum_i u_i^2\), and \(M,B\) for the numbers of missing template triples and extra crossing edges, respectively, one has
\begin{equation}\label{eq:split}
 D(H)-\sum_iD(H_i)\ \ge\ \frac{M+B}{40}+\frac{nS}{8}.
\end{equation}
\end{enumerate}
\end{prop}
\begin{proof}
Lemma~\ref{lem:local} implies that for some fixed \(\eta>0\) and all large \(n\), if \(\delta_1(H)\ge(1/7-\eta)n^2\) we have a partition with the stated sizes, at most \(10^{-7}m^2\) missing template triples at each vertex and internal minimum degree at least \(m^2/8\) in each class. Otherwise counterexamples with \(\eta\downarrow0\) and \(n\to\infty\) would contradict that lemma. In the complementary case delete a minimum-degree vertex. The decrease in \(D\) is at least \(\eta n^2-n/7+1/21\), which suffices with \(a=\eta/2\).

\step{Counting missing completions}
For a pair \(xy\) in different classes let \(\ell(xy)\) count missing template triples through the pair. Mark the pair if \(\ell(xy)\ge m/20\). The graph of marked pairs has maximum degree at most \(2\cdot10^{-7}m^2/(m/20)\) and at most \(3M/(m/20)\) edges. The number \(W\) of unordered triples containing at least two marked pairs satisfies
\[
 W\le\sum_x\binom{d_{\rm marked}(x)}2
 \le 6\cdot10^{-7}\cdot20^2 M=3M/12500 .
\]
We use the following observation from \cite[Lemma 7.2]{JPY}. For any two split pairs of an extra edge, every common template completion is missing for at least one of them, since otherwise four vertices span three edges.
For an extra edge on three classes, the two completion classes for each pair are among the three unused classes. Any two such two-element sets intersect. Thus any two pairs have total missing count at least \(0.999m\), so at least two pairs are marked.

An extra edge \(xx'y\) with \(x,x'\in V_i\), \(y\in V_j\), \(j\ne i\), satisfies \(\ell(xy)+\ell(x'y)\ge1.998m\), since both completion classes are common. Unless counted by \(W\), the edge has one marked pair with at least \(1.948m\) missing completions.
For fixed \(xy\), all possible \(x'\) are independent in \(L_{H_i}(x)\), by the four-vertex condition. Their number is at most \(0.9m\), since a larger independent set would leave fewer than
\((1.001-0.9)1.001m^2<m^2/8\) possible edges in that link.
The same estimate holds in \(V_j\). Thus one marked pair accounts for at most \(1.8m\) two-class extra edges.
Summing missing counts over marked pairs counts each absent template triple at most once, apart from at most two additional counts for triples counted by \(W\). Consequently
\begin{equation}\label{eq:extras}
 B\le W+\frac{1.8}{1.948}(M+2W)\le 19M/20 .
\end{equation}

\step{The size term}
Expand the template count using \(\sum_i u_i=0\), vertex degree five and pair degree two in \(J\). This gives
\[
 D(H)-\sum_iD(H_i)
 = M-B+\frac{nS}{7}-\sum_{ijk\in J}u_i u_j u_k-\frac1{21}\sum_i u_i^3 .
\]
The last two terms in absolute value sum to at most
\((5/3+1/21)\max_i|u_i|\,S\), by the arithmetic--geometric mean inequality applied to absolute cubes. Hence the size contribution is at least \(nS/8\), and \eqref{eq:extras} gives \(M-B\ge M/20\ge (M+B)/40\).
\end{proof}

\secname{Counting pairs below a codegree threshold}\label{sec:tail}

Write \(z_+=\max\{z,0\}\). For a real \(s>0\), define
\begin{align}
 T_s(H)&=\frac{sn}{2}+\sum_{\{x,y\}\subset V(H)}\pos{s-d_H(x,y)},\label{eq:T}\\
 F_s(x)&=\frac{5x^2}{12}\sum_{j\ge0}6^{-j}
               \pos{s-\frac{x}{3\cdot6^j}},\qquad x\ge0 .\label{eq:F}
\end{align}
The term \(sn/2\) cancels the diagonal correction in the terminal calculation below. The summand indexed by \(j\) describes pairs that first separate at level \(j+1\) in a balanced construction. Such pairs have codegree \(x/(3\cdot6^j)\) in the idealized model.

\begin{thm}\label{thm:tail}
There are absolute constants \(C,N>0\) such that, for every \(\K\)-free \(H\) on \(n\) vertices and every \(s\ge N\),
\begin{equation}\label{eq:tail}
 F_s(n)-C D(H)\le T_s(H)
 \le F_s(n)+C\bigl(D(H)+s\sqrt{nD(H)}\bigr).
\end{equation}
\end{thm}

\begin{proof}
Let \(q=q_s(x)\) be the largest member of \(\{1,1/6,1/36,\ldots\}\) with \(xq\le 3s\). The geometric sums in \eqref{eq:F} give
\begin{align}
 F_s(x)&=qsx^2/2-q^2x^3/7,\label{eq:closed}\\
 F_s(n)&=6F_s(n/6)+Q_0,\qquad Q_0=\frac{5n^2}{12}\pos{s-n/3} .\label{eq:rec}
\end{align}
The function is continuous at a change of \(q\). On each smooth interval, with \(z=xq/s\in[0,3]\),
\[
 F_s'(x)=s^2(z-3z^2/7),\qquad F_s''(x)=qs-6q^2x/7 .
\]
As \(x\) increases through a breakpoint, \(z\) goes from \(3\) to \(1/2\) and the derivative jumps upwards by \(5s^2/4\). Thus \(F_s\) is \(6s^2/7\)-Lipschitz and \(F_s(x)+3nx^2/7\) is convex on \([0,n]\). At a split as in Proposition~\ref{prop:split}, Jensen's inequality and the Lipschitz bound give
\begin{equation}\label{eq:jensen}
 -3nS/7\le\sum_i F_s(n_i)-6F_s(n/6)
       \le (6s^2/7)\sum_i|u_i|.
\end{equation}

\step{One recursive step}
Take \(N\ge\max\{N_0,1\}\) and keep \(s\) fixed. Stop when \(n\le s\). All pairs then have codegree at most \(s\), and
\[
 T_s(H)=sn^2/2-3e(H)=F_s(n)+3D(H).
\]
If \(n>s\) and a vertex is deleted, the change in \(T_s\) in absolute value is at most \(s/2+(n-1)s+d_H(v)\). Indeed the total codegree lost by surviving pairs is exactly \(d_H(v)\). The change in \(F_s\) is at most \(6s^2/7\). These changes cost \(O(n^2)\), bounded by a constant times the decrease in \(D\).

In the split case, replace all crossing triples by the template. Each edited triple changes the sum in \eqref{eq:T} by at most three. Internal codegrees in the repaired system equal those in the corresponding \(H_i\), so
\[
 \left|T_s(H)-\sum_i T_s(H_i)-Q\right|\le3(M+B),\quad
 Q=\sum_{i<j}n_i n_j\left(s-\sum_{k:\,ijk\in J}n_k\right)_{\!+}.
\]
We claim
\begin{equation}\label{eq:q}
 -O(nS)\le Q-Q_0\le O\Big(s^2\sum_i|u_i|\Big).
\end{equation}
For the lower bound, \(Q_0=0\) if \(s\le n/3\). Otherwise dropping positive parts gives
\[
 Q\ \ge\ s\sum_{i<j}n_i n_j-3\sum_{ijk\in J}n_i n_j n_k
 =Q_0+\frac{n-s}{2}S-3\sum_{ijk\in J}u_i u_j u_k .
\]
Here \(s<n\), and the cubic estimate in Proposition~\ref{prop:split} applies.
For the upper bound, \(Q=Q_0=0\) when \(n\ge4s\), as the two completion classes have total size at least \(1.998n/6\). When \(n<4s\), changing a product \(n_i n_j\) to \(m^2\) costs \(O(s(|u_i|+|u_j|))\), multiplied by at most \(s\). The positive part is 1-Lipschitz in its argument, giving the claimed order for the remaining change.

\step{Summing over the recursion}
Write \(E(H)=T_s(H)-F_s(n)\). At each nonterminal node \(A\) let \(n_A\) denote its order and \(b_A\) its deficit minus the sum of its children's deficits. By \eqref{eq:split}, \eqref{eq:rec}, \eqref{eq:jensen} and \eqref{eq:q}, the change \(E(A)-\sum_{A'}E(A')\), summed over its children \(A'\), is at least \(-O(b_A)\) and at most
\(O(b_A)+O(s^2\sum_i |u_{A,i}|)\), with the latter size term only at splits.
All \(b_A\) and terminal deficits are nonnegative and together sum to \(D(H)\). Thus the lower bound follows immediately.

For the upper bound sum only over split nodes in the next two displays. By Cauchy--Schwarz,
\[
 \sum_A\sum_i |u_{A,i}|
 \le \left(\sum_A\frac{6}{n_A}\right)^{1/2}
     \left(\sum_A n_A S_A\right)^{1/2},
 \qquad \sum_A n_A S_A\le8D(H).
\]
Each child at a split has size at most \(n_A/5\). Even with deletions between splits, the split sizes along a vertex's path decrease at least geometrically and exceed \(s\). Hence
\[
 \sum_A\frac1{n_A}
 =\sum_{v\in V(H)}\sum_{A:\,v\in V(A)}\frac1{n_A^2}
 \le \frac{25n}{24s^2}.
\]
Multiplying the resulting estimate by \(s^2\) gives the second error term in \eqref{eq:tail}.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:main}]
If \(N\le s<n\) and \(\delta_2(H)\ge s\), then \(T_s(H)=sn/2\).
Put \(z=nq_s(n)/s\). We have \(1/2\le z\le3\), so by \eqref{eq:closed}
\[
 \frac{F_s(n)}{ns^2}=\frac z2-\frac{z^2}{7}\ \ge\ \frac3{14}.
\]
Theorem~\ref{thm:tail} now forces
\begin{equation}\label{eq:paid}
 D(H)\ge C^{-1}\left(\frac{3ns^2}{14}-\frac{sn}{2}\right).
\end{equation}
Set \(s=c(n-2)\) for fixed \(c>0\). Divide by \(\binom n3\) and use
\(n^3/(21\binom n3)=2/7+O(1/n)\). Taking the lower limit gives the left side of \eqref{eq:main} with \(\kappa=9/(7C)\).
\end{proof}

\begin{cor}\label{cor:pairs}
Let \(s\to\infty\), \(s=o(n)\) and \(D(H)=o(ns^2)\). Then
\[
 T_s(H)/(ns^2)=z/2-z^2/7+o(1),\qquad z=nq_s(n)/s .
\]
If for some fixed \(0<\epsilon<1\) the interval \([(1-\epsilon)s,(1+\epsilon)s]\) avoids all \(n/(3\cdot6^j)\), \(j\ge0\), then
\[
 \#\{\{x,y\}:d_H(x,y)<s\}=(1+o(1))q_s(n)n^2/2 .
\]
The same holds with \(d_H(x,y)\le s\).
\end{cor}
\begin{proof}
The first assertion is \eqref{eq:tail}. For fixed \(n\), \(F_t(n)\) is affine in \(t\) throughout the indicated interval, with slope \(q_s(n)n^2/2\). The left and right derivatives of the convex function \(T_t(H)\) at \(s\) count the respective pairs plus \(n/2\). Both derivatives lie between the two adjacent secant slopes taken over intervals of length \(\epsilon s\). By \eqref{eq:tail} these differ from the stated slope by \(o(ns)\), and \(q_s(n)n^2\) has order \(ns\).
\end{proof}

\subsection{The role of the breakpoints}
The square-root error in \eqref{eq:tail} can be removed away from the breakpoints. Conversely, at a breakpoint it can be attained up to an absolute factor.

\begin{prop}\label{prop:away}
Suppose \(s\ge 2N\), \(0<\epsilon\le1/2\), and \([(1-\epsilon)s,(1+\epsilon)s]\) contains no \(n/(3\cdot6^j)\), \(j\ge0\). Then
\begin{align*}
 |T_s(H)-F_s(n)|&=O(D(H)/\epsilon),\\
 \left|\#\{\{x,y\}:d_H(x,y)<s\}-\frac{q_s(n)n^2-n}{2}\right|
   &=O\bigl(D(H)/(\epsilon^2s)\bigr).
\end{align*}
The second estimate also holds with \(\le s\).
\end{prop}
\begin{proof}
Let \(h=\epsilon s\), and denote averaging in the threshold over \([s-h,s+h]\) by a bar. We first show \(\abs{\overline T(H)-\overline F(n)}=O(D(H)/\epsilon)\) for \emph{any} such interval, even across breakpoints.

In \eqref{eq:F} and in \(Q\), the positive part \((s-y)_+\) becomes
\(\psi(y)=(2h)^{-1}\int_{s-h}^{s+h}(t-y)_+\,dt\). For \(y\ge0\), \(\psi\) vanishes above \(s+h\), is bounded by \(s+h\), and has first derivative bounded in absolute value by one and Lipschitz with constant \(1/(2h)\).
It follows that \(\overline F'\) is Lipschitz with constant \(O(s/\epsilon)\). Indeed for \(r=6^{-j}\) the second derivative of \(r x^2\psi(rx/3)\) is bounded almost everywhere by \(O(r(s+s^2/h))\), since only \(rx\le3(s+h)\) contributes. These bounds are summable, and the first derivatives are continuous.

Run the recursion down to order at most \(s/2\). For orders \(n>s/2\) the deletion estimate still costs \(O(n^2)\). At a split, cancellation of \(\sum_i u_i\) and the derivative bound give
\(\abs{\sum_i\overline F(n_i)-6\overline F(n/6)}=O(nS/\epsilon)\).
For \(\overline Q\) the analogous bound
\(\abs{\overline Q-\overline Q_0}=O(nS/\epsilon)\)
follows by Taylor expansion along \(n_i(\lambda)=m+\lambda u_i\), \(0\le\lambda\le1\).
Indeed when \(n\ge5s\) both terms vanish throughout this segment. Otherwise the second partial derivatives of each product \(n_i n_j\psi(n_k+n_\ell)\) are \(O(s+n+n^2/h)=O(n/\epsilon)\) wherever defined, with continuous first derivatives. The linear term vanishes by the equal pair and vertex degrees of \(J\).
Thus all errors are covered by \eqref{eq:split} and the deletion costs, with a factor \(O(1/\epsilon)\). At terminal nodes the difference is \(3D\) for every threshold being averaged. This proves the averaged estimate.

Under the stated avoidance hypothesis \(\overline F(n)=F_s(n)\). Convexity gives \(T_s(H)\le\overline T(H)\), and \eqref{eq:tail} gives the other direction.
Apply the same argument at \(s\pm h/2\) with averaging radius \(h/4\), then use the secant bounds from Corollary~\ref{cor:pairs}. For these shifted averages one can again stop at \(s/2\), since all averaged thresholds exceed \(s/2\). This gives the second estimate.
\end{proof}

\step{An example at a breakpoint}
Let \(n=6m\), \(s=n/3\), and \(t=\lfloor n^{3/4}\rfloor\). Use the template with sizes \(m+t,m-t,m,m,m,m\), filling each class with a balanced iterated construction. Each child has deficit \(O(n^2)\) by the lower bound for \(B_n\) in \cite[Theorem 1.4]{BLPV}. The expansion in Proposition~\ref{prop:split} gives \(D(H)=2nt^2/7+O(n^2)\).
In \(Q\) the pair of classes \(3,4\) has completion classes \(2,5\), yielding \(m^2t\) by itself, while \(Q_0=0\). All children are terminal for threshold \(s\).
By \eqref{eq:jensen},
\[
 T_s(H)-F_s(n)\ \ge\ m^2t-6nt^2/7=\Omega(n^2t).
\]
Here \(D(H)=o(n^2t)\) while \(s\sqrt{nD(H)}=\Theta(n^2t)\), as claimed.

\secname{A two-rate orientation construction}\label{sec:upper}

Here we give a continuous family of terminal constructions that improves the uniform coefficient obtained by stopping the balanced recursion at a random tournament. All limits in this section are for fixed parameters.

\subsection{The rule}
Divide the vertices into six classes as equally as possible. Call \(12,36,45\) inactive pairs of labels. On the remaining pairs specify default directions, written \(ij\) for \(i\to j\), in two sets
\[
 A=\{13,35,51,24,46,62\},\qquad B=\{14,43,32,25,56,61\}.
\]
Choose \(0\le p\le1/32\) and put \(a=3p\), \(b=4p\).
Independently orient every vertex pair. Inside a class use fair orientations. Between active classes follow the default direction except for a reversal of probability \(a\) on \(A\) or \(b\) on \(B\). The directions on inactive pairs are ignored.

\begin{figure}[ht]
\centering
\begin{minipage}[c]{.39\textwidth}
\centering
\begin{tikzpicture}[scale=1.02,vertex/.style={circle,draw=navy,fill=white,
inner sep=2pt,minimum size=16pt,font=\small\bfseries,text=navy},
arr/.style={-{Latex[length=2mm]},thick,shorten >=1pt,shorten <=1pt}]
\foreach \i/\t in {1/90,4/150,3/210,2/270,5/330,6/30}{
\node[vertex] (p\i) at (\t:1.85) {\i};}
\foreach \i/\j in {1/3,3/5,5/1,2/4,4/6,6/2}{
\draw[arr,teal] (p\i) -- (p\j);}
\foreach \i/\j in {1/4,4/3,3/2,2/5,5/6,6/1}{
\draw[arr,navy] (p\i) -- (p\j);}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.59\textwidth}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Labels & Reversed default arcs\\
\midrule
\(134\) & \(14,43\)\\
\(156\) & \(56,61\)\\
\(235\) & \(25,32\)\\
\(135\) & \(13,35,51\)\\
\bottomrule
\end{tabular}
\par\medskip
\textcolor{teal}{The two directed triangles} have reversal probability \(3p\).
\textcolor{navy}{The directed hexagon} has reversal probability \(4p\).
\end{minipage}
\caption{Default directions and the complete list of permitted non-template triples on three distinct classes. Every active arc omitted from a row must be in its default direction.}
\label{fig:rule}
\end{figure}

Use the following edge rule.
\begin{enumerate}
\item For a single label, or for two labels forming an active pair, take exactly the cyclic triangles. For two inactive labels take no edges.
\item For three distinct labels with an inactive pair, take the triple exactly when its labels form an edge of \(J\) and both active directions are default.
\item For three distinct labels with all pairs active, take the cyclic triangles whose labels form an edge of \(J\) or which have at least two reversals.
\end{enumerate}
The six edges of \(J\) containing an inactive pair are
\(123,125,136,145,345,356\). Their two active arcs form a directed path. The other four edges of \(J\) are \(146,234,246,256\), each a default directed cycle. For a nonedge of \(J\), the third rule gives exactly the table in Figure~\ref{fig:rule}.

\begin{lemma}\label{lem:orient}
Every realization of this construction is \(\K\)-free.
\end{lemma}
\begin{proof}
On at most two classes all edges are cyclic triangles in a tournament. Their link at a vertex is bipartite, with parts its in- and out-neighbors.

Suppose \(x,x'\) have the same label and \(y,z\) have distinct other labels. If both \(xyz\) and \(x'yz\) are edges, directions from \(x,x'\) to any active common class among \(y,z\) agree. Indeed the rule either prescribes default directions or requires a cycle through the fixed arc on \(yz\). Thus neither \(xx'y\) nor \(xx'z\) can be an edge. If both \(xx'y\) and \(xx'z\) are edges, then \(y,z\) have the same direction relative to \(x\), and also relative to \(x'\). This prevents the required directed path through the repeated class or a directed cycle, so neither three-class edge can occur.

For four distinct labels, the template allows only two edges. Any violation must include a row of Figure~\ref{fig:rule}. No two rows coexist on four labels. The first three have pairwise union of size five, and the last row conflicts with each on the direction of their shared pair.
The permutation \((1\,3\,5)(2\,6\,4)\) preserves the rules and cycles the first three rows. Thus the following four checks suffice.
\begin{itemize}
\item For \(134\) and fourth label \(2\), edge \(234\) would require all its arcs reversed since \(43\) is reversed. This reverses \(32\), excluding \(123\).
\item For \(134\) and label \(5\), the reversals of \(14,43\) exclude \(145,345\) respectively.
\item For \(134\) and label \(6\), edge \(146\) would require all arcs reversed, hence \(61\) reversed, excluding \(136\).
\item For \(135\) it suffices by the same permutation to use label \(2\). Reversals of \(13,51\) exclude \(123,125\) respectively.
\end{itemize}
Thus no four vertices span three edges.
\end{proof}

\subsection{Codegrees and density}
Define
\[
 q(p)=1/4+14p-50p^2,\qquad u(p)=q(p)/6,\qquad
 d(p)=41/144-7p/6+13p^2/4-13p^3/4 .
\]
\begin{lemma}\label{lem:probs}
For fixed \(0\le p\le1/32\), with probability tending to one the construction has minimum codegree \((u(p)+o(1))n\) and edge density \(d(p)+o(1)\).
\end{lemma}
\begin{proof}
Condition on the direction of a fixed pair. In units of \(m=n/6\), up to \(O(1/m)\), the expected codegrees have the following lower bounds.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Type of pair & Conditional mean divided by \(m\)\\
\midrule
Same label & \(1/4+2a(1-a)+2b(1-b)=q(p)\)\\
Reversed active pair & at least \(1-b\)\\
Default active pair or inactive pair & at least \(2(1-b)^2\)\\
\bottomrule
\end{tabular}
\end{center}
For the first line the same class contributes \(1/4\), and each active neighbor with reversal rate \(r\) contributes \(r(1-r)\). For the second, each endpoint class contributes \((1-r)/2\) by the cyclic triangle rule. For the third, each of the two template completion classes contributes at least \((1-b)^2\). Since \(q\) is increasing and \(q(1/32)=327/512<7/8\), the minimum comes from the first line.

For a fixed pair the completion indicators are conditionally independent, since each third vertex uses its own two new orientations. Hoeffding's inequality with tolerance \(n^{2/3}\), followed by a union bound over pairs, gives simultaneous concentration about these conditional means. The edge count concentrates about its unconditional mean by bounded differences, since changing a single orientation affects at most \(n-2\) triples.

To calculate the mean density, count edges in units of \(m^3\). Single-class triples contribute \(1/4\) in the limit. Two-class triples contribute \(6a(1-a)+6b(1-b)\). The three-class contribution is
\begin{align*}
 &6(1-a)(1-b)
 +3\big((1-a)(1-b)^2+ab^2\big)
 +\big((1-a)^3+a^3\big)\\
 &\hspace{38mm}{}+3(1-a)b^2+a^3.
\end{align*}
The terms count the six paths, the three mixed cycles, the cycle \(246\), and the four additional rows in Figure~\ref{fig:rule}. Adding the contributions and dividing by \(36\), the limit of \(\binom n3/m^3\), gives \(d(p)\).
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:main}]
Let
\[
 G(p)=36(2/7-d(p))=1/28+42p-117p^2+117p^3 .
\]
We verify \(G(p)\le(16/5)q(p)^2\) on \([0,1/32]\). The difference is
\[
 h(p)=8000p^4-4597p^3+\tfrac{3321}5p^2-\tfrac{98}5p+\tfrac{23}{140}.
\]
Here \(h''\) is decreasing and \(h''(1/32)=44817/80>500\). At \(p_{\rm ref}=9/500\),
\[
 h(p_{\rm ref})=\frac{627041}{875000000}>\frac7{10000},
 \qquad |h'(p_{\rm ref})|=\frac{1477}{50000}<\frac3{100}.
\]
Completing the square in the quadratic Taylor lower bound gives
\(h(p)\ge h(p_{\rm ref})-h'(p_{\rm ref})^2/1000>0\).

Take the largest integer \(k\ge0\) such that \(x=6^kc<1/4\). Then \(1/24\le x<1/4\). If \(x<u(1/32)\), choose \(p\) with \(u(p)=x\). Use a slightly larger parameter to obtain strict slack in the minimum codegree, then let that parameter decrease to \(p\) after taking the large-order limit. The limiting deficit at this scale is at most \((16/5)x^2\).
If \(x\ge u(1/32)\), use all cyclic triangles of a fair random tournament, of limiting minimum codegree fraction and density both \(1/4\). Its deficit \(1/28\) is at most \((16/5)x^2\) because \((16/5)(327/512)^2>9/7\).

Place this terminal construction in each of the \(6^k\) leaves of a balanced \(k\)-level \(J\)-construction. For fixed \(c\) the depth is fixed. Pairs first separating above the leaves have at least \((2\cdot6^{-k}+o(1))n\) completions. The slack at the leaves absorbs rounding and random fluctuations, giving the required \(c(n-2)\) for every sufficiently large \(n\).
In one balanced step the limiting density transforms by \(d\mapsto10/36+d/36\), with fixed point \(2/7\). The overall deficit is thus at most \(36^{-k}(16/5)x^2=(16/5)c^2\).
\end{proof}

\secname{Limits along geometric sequences}\label{sec:limits}

The recursion also gives information on possible leading terms. To handle the exact finite codegree constraint without assuming continuity of \(f\), we will glue together six copies along a small common set.

\begin{lemma}\label{lem:glue}
For \(0<u<1/4\),
\[
 \Dp(u/6)\le \Dm(u)/36 .
\]
More precisely, for \(0<\alpha<1/4\) and \(0<v<u/(6-5\alpha)\) one has
\(\Dp(v)\le \Dm(u)/36+O(\alpha)\), with an absolute implied constant.
\end{lemma}
\begin{proof}
First, for every sufficiently large integer \(m\), one can find a \(\K\)-free system \(H_m\) on \(m\) vertices having density at least \(2/7-\Dm(u)-o(1)\) and minimum codegree at least \((u-o(1))m\).
To see this, take a system of arbitrarily large order from a sequence realizing \(\Dm(u)\) whose density is within \(1/m\) of its limit. Take a uniform \(m\)-subset. Conditional on a pair being selected, its codegree has a hypergeometric distribution of mean at least \(u(m-2)\). The expected number of pairs falling below \(u(m-2)-m^{2/3}\) is at most \(\binom m2\exp(-\Omega(m^{1/3}))\). The expected induced density is the original density. Since the probability of failure is \(o(1)\) and densities are bounded by one, some successful sample has at least the claimed density.

For any sufficiently large target size \(n\), choose \(m=n/(6-5\alpha)+O(1)\) with \(6m\equiv n\pmod5\), and set \(r=(6m-n)/5\). Then \(r/m\to\alpha\).
Take six copies of \(H_m\), identifying the same \(r\) vertices in each copy as a set \(U\). Denote their disjoint remaining sets by \(V_i\). Retain all copy edges and add the \(J\)-template triples on the six \(V_i\)'s alone.

Four vertices in a single copy or outside \(U\) are safe by construction. With two vertices in \(U\) and two in distinct \(V_i\)'s there are at most two copy edges. With one vertex in \(U\) and vertices in two or three distinct \(V_i\)'s there is at most one edge, either a copy edge or a template edge. This proves \(\K\)-freeness. Every pair in a common copy keeps at least \((u-o(1))m\) completions. All other pairs have \(2(m-r)\) completions. Thus \(\delta_2\ge v(n-2)\) for all sufficiently large \(n\).

The edge count is
\[
 6e(H_m)-5e(H_m[U])+10(m-r)^3 .
\]
After normalization the density is at least
\(2/7-\Dm(u)/36-O(\alpha)-o(1)\), by comparison with \(r=0\). This holds for every sufficiently large \(n\). Taking \(v=u/6\) and then \(\alpha\downarrow0\) gives the first assertion.
\end{proof}

\begin{thm}\label{thm:profile}
For every \(0<t<1/4\), the following two limits exist and coincide.
\[
 P(t)=\lim_{j\to\infty}36^j\Dm(t/6^j)
     =\lim_{j\to\infty}36^j\Dp(t/6^j).
\]
The function \(P\) is nondecreasing, right-continuous and satisfies \(P(t/6)=P(t)/36\). In particular, writing \(\rho(t)=P(t)/t^2\), we have
\[
 \lim_{j\to\infty}\frac{2/7-f(t/6^j)}{(t/6^j)^2}
 =\rho(t),\qquad
 \rho(t/6)=\rho(t),\qquad
 \kappa\le\rho(t)\le16/5 .
\]
\end{thm}
\begin{proof}
Lemma~\ref{lem:glue} gives the interlacing inequalities
\[
 36^{j+1}\Dp(t/6^{j+1})
 \le36^j\Dm(t/6^j)\le36^j\Dp(t/6^j).
\]
The rightmost sequence is nonincreasing and bounded below by \(\kappa t^2\), so the two limits agree. Monotonicity in \(t\) follows from inclusion of feasible families. The scaling identity follows by an index shift.
For fixed \(j\) and \(0<\alpha<1/4\), take \(t<t'<6t/(6-5\alpha)\) within the domain. Apply the second part of Lemma~\ref{lem:glue} with \(u=t/6^j\), \(v=t'/6^{j+1}\) to get
\[
 P(t')\le 36^{j+1}\Dp(t'/6^{j+1})
 \le 36^j\Dm(t/6^j)+O(36^{j+1}\alpha).
\]
First take \(t'\downarrow t\), then \(\alpha\downarrow0\), and finally \(j\to\infty\). This proves right-continuity. The bounds on \(\rho\) follow from Theorem~\ref{thm:main}.
\end{proof}

\step{A sharper bound on one sequence}
At \(t=1/24\), taking \(p\downarrow0\) in Section~\ref{sec:upper} gives \(\Dp(t)\le1/1008\). Thus \(\rho(1/24)\le4/7\). This estimate and the uniform upper bound do not imply that \(\rho\) varies with \(t\).
In fact the unrestricted normalized limit exists if and only if \(\rho\) is constant. For the reverse implication write \(c=t6^{-j}\) with \(t\) in a compact interval \([t_0,6t_0]\subset(0,1/4)\). If \(P(t)=Lt^2\), the monotone-in-\(t\) functions \(36^j\Delta_\pm(t6^{-j})\) converge uniformly there by bracketing with a finite mesh and using continuity of \(Lt^2\). Division by \(t^2\) proves the claim.

\secname{A penalty formulation for the unrestricted problem}\label{sec:soft}

Sections~\ref{sec:soft}--\ref{sec:continuity} concern all \(\K\)-free triple systems. In Section~\ref{sec:blocks} we will impose a separate structural restriction. We keep track of this distinction because an obstruction for a particular construction need not apply to the unrestricted maximum.

For \(\lambda>0\) put
\[
 Z_s(H)=\sum_{\{x,y\}\subseteq V(H)}(s-d_H(x,y))_+,\qquad
 G_{\lambda,n}(u)=\min_H\frac{6}{n^3}\bigl(D(H)+\lambda Z_{un}(H)\bigr),
\]
where \(H\) ranges over all \(\K\)-free systems of order \(n\). The normalization agrees asymptotically with the edge-density deficit. The factor \(6\) is used for both terms. The following identity describes exactly what happens when we take the scaling limit before sending the penalty to infinity.

\begin{thm}\label{thm:dual}
The limits
\[
 G_\lambda(u)=\lim_{n\to\infty}G_{\lambda,n}(u),\qquad
 P_\lambda(t)=\lim_{j\to\infty}36^jG_\lambda(t6^{-j})
\]
exist for \(0<u,t<1/4\). Each \(P_\lambda\) is continuous, and
\begin{equation}\label{eq:dual}
 \sup_{\lambda>0}P_\lambda(t)=P(t-),\qquad
 P(t)=\lim_{v\downarrow t}\sup_{\lambda>0}P_\lambda(v).
\end{equation}
In particular
\begin{equation}\label{eq:minmax}
 \inf_{0<t<1/4}\rho(t)=
 \sup_{\lambda>0}\ \inf_{0<u<1/4}\frac{G_\lambda(u)}{u^2}.
\end{equation}
For each fixed \(\lambda\) the inner infimum can be taken on a compact subinterval of \((0,1/4)\).
\end{thm}

\subsection{Finite sampling and the recursion at fixed penalty}
We first record convergence in the order of the system. All the estimates below for \(G_\lambda\) also hold at \(u=0,1/4\) when those values are needed. For \(m\ge3\),
\begin{equation}\label{eq:finite}
 G_{\lambda,m}(u)-\frac{3}{m}
       -6\lambda\left(\frac1m+\frac1{4\sqrt m}\right)
 \ \le\ G_\lambda(u)\ \le\
 G_{\lambda,m}(u)+\frac{3\lambda u}{m}.
\end{equation}
Indeed, sample \(m\) vertices uniformly from an \(n\)-vertex optimizer. The expected normalized edge loss from sampling is at most \(3/m\). For a given pair conditional on inclusion, the sampled codegree divided by \(m\) has mean within \(2/m\) of the old codegree divided by \(n\), and standard deviation at most \(1/(2\sqrt m)\) by the hypergeometric variance formula. The positive part is 1-Lipschitz and the normalized count of pairs decreases under sampling. This proves the left inequality with a lower limit. For the right inequality take a balanced blow-up of an \(m\)-vertex optimizer with no edges containing two vertices from the same class. As \(n\to\infty\) the only extra penalty comes from pairs in a common class, giving \(3\lambda u/m\). This bounds the upper limit. Taking \(m\to\infty\) proves existence and uniform convergence. In particular \(G_\lambda\) is continuous.

For \(0<u<1/4\) feasible systems for the hard problem have \(Z_{un}=O(n^2)\). Hence \(0\le G_\lambda(u)\le\Dm(u)\le(16/5)u^2\). A balanced split with identical children gives
\(G_\lambda(u/6)\le G_\lambda(u)/36\) since cross pairs have no penalty. This proves existence of \(P_\lambda\) and \(P_\lambda\le P\).

\begin{lemma}\label{lem:penrec}
Fix \(\lambda>0\). There is a \(\gamma=\gamma(\lambda)\in(0,1/144)\) such that for all \(0<u<\gamma\),
\begin{equation}\label{eq:bellman}
 G_\lambda(u)=\min_{x\in\mathcal X}
 \left\{Q_J(x)+\sum_{i=1}^6x_i^3 G_\lambda(u/x_i)\right\},
\end{equation}
where \(\mathcal X=\{x:\sum x_i=1,\ |6x_i-1|\le10^{-3}\}\) and
\[
 Q_J(x)=\frac27\left(1-\sum_i x_i^3\right)
             -6\sum_{ijk\in J}x_ix_jx_k.
\]
On \(\mathcal X\) we have \(Q_J(x)\ge(3/4)\sum_i(x_i-1/6)^2\).
Moreover \(0\le G_\lambda(6u)/36-G_\lambda(u)=O_\lambda(u^4)\).
\end{lemma}
\begin{proof}
The upper bound for any \(x\) follows by inserting independent nearly optimal systems in the six parts of sizes \(x_i n+O(1)\). Cross pairs have more than \(un\) completions. Uniform convergence and continuity justify rounding. We give details of the converse since a direct estimate using the total number of wrong triples would restrict the penalty multiplier.

\step{Deleting vertices}
Consider orders \(n\to\infty\), parameters \(u\to0\) and optimizers. Then \(D=o(n^3)\) by \eqref{eq:finite} and the quadratic upper bound. For any fixed \(\eta>0\) delete vertices of degree below \((1/7-\eta)m^2\) at the current order \(m\), keeping \(s=un\) fixed. Each deletion decreases \(D\) by at least \(\eta m^2/2\) while \(m\ge n/2\). Thus there are \(o(n)\) deletions, and throughout, \(D=o(m^3)\). At each deletion the increase of \(Z_s\) is at most the number of pairs of current codegree at most \(s+1\). This is \(o(m^2)\) uniformly. Indeed at any fixed depth \(L\) the stability input makes the current system \(o(m^3)\) edits from the balanced model. Apart from \(o(m^2)\) pairs, pairs separating by depth \(L\) have codegree at least \(6^{-L}m\), and at most \((6^{-L}+o(1))m^2\) pairs have yet to separate. Let \(L\to\infty\). For fixed \(\lambda\) each deletion therefore decreases \(D+\lambda Z_s\) by at least \(\eta m^2/4\) for large orders.

\step{Splitting with a large multiplier}
In a sequence with minimum vertex degree at least \((1/7-o(1))m^2\) and \(s=o(m)\), use Lemma~\ref{lem:local}. It applies again in every child, to any fixed depth, by its internal minimum-degree conclusion. Thus within each first-level child, every vertex \(v\) has only \(o(m)\) partners \(w\) with child codegree below \(s\). For completeness, the partners that separate from \(v\) in any one fixed subsequent split have a positive linear number of template completions. Each low pair there needs linearly many missing triples through \(v\), and \(v\) lies in \(o(m^2)\) such triples. The remaining partners lie in its final class of size \(O(6^{-L}m)\), and \(L\) is arbitrary.

Use the marking rule of Proposition~\ref{prop:split}. As the maximum incident missing count is \(o(m^2)\), the number \(W\) of triples containing at least two marked pairs is \(o(M)\), meaning it is bounded by \(\epsilon_m M\) for \(\epsilon_m\to0\). The number of marked pairs is \(O(M/m)\). Only a two-class extra edge can reduce the penalty of a within-class pair, and only if its child codegree is below \(s\). Any such extra edge contains a marked pair. Each marked pair can occur in only \(o(m)\) such edges by the preceding uniform partner bound at its two endpoints. We obtain
\[
 \sum_i Z_s(H_i)-Z_s(H)\le o(M).
\]
Together with \eqref{eq:extras} this gives \(M-B\ge\lambda(\sum_i Z_s(H_i)-Z_s(H))\) for all sufficiently large orders. The conclusion includes \(M=0\).

\step{Uniform thresholds and the limit}
By the contradiction-sequence argument used in Proposition~\ref{prop:split}, the last comparison and a split in \(\mathcal X\) hold for some fixed \(\eta>0\) when \(\delta_1\ge(1/7-\eta)m^2\), \(s/m\) is sufficiently small and \(m\) is sufficiently large. Fix that \(\eta\). The deletion estimates above likewise hold for all sufficiently small fixed \(u\) and all sufficiently large \(n\), by contradiction with a sequence \(u\to0\), \(n\to\infty\). In particular \(m\ge n/2\) throughout. Shrink \(\gamma\) so both conclusions apply.

For fixed \(u<\gamma\), the number of deletions in optimizers must in fact be \(o(n)\) as \(n\to\infty\). If \(m/n\to r<1\) along a subsequence, the remaining normalized cost in the original units is at least \(r^3G_\lambda(u/r)\ge r^3G_\lambda(u)\) by monotonicity. The decrease was at least \((6\eta/16)(1-r)\) in those units. This contradicts \((1-r^3)G_\lambda(u)\le 3(1-r)(16/5)u^2\) after a further reduction of \(\gamma\).
Now take a limit of the six proportions of the surviving system. The split comparison, uniform convergence, and the identity for the crossing cost give the reverse bound in \eqref{eq:bellman}.

\step{Comparing the optimal split to the uniform one}
For \(v\le w\le2v\) sufficiently small,
\[
 0\le G_\lambda(w)-G_\lambda(v)\le O_\lambda(v)(w-v).
\]
Indeed an optimizer at \(v\) has \(D=O(v^2n^3)\) for large \(n\). By Theorem~\ref{thm:tail} at threshold \(3vn\), the number of pairs of codegree at most \(2vn\) is \(O(vn^2)\). Evaluating the larger penalty on the same optimizer proves the bound. By the expansion in Proposition~\ref{prop:split}, \(Q_J(x)\ge(3/4)\sum_i(x_i-1/6)^2\) on \(\mathcal X\).
Writing \(b=\|x-(1/6,\ldots,1/6)\|_2\), the sum of child terms differs from \(G_\lambda(6u)/36\) by \(O_\lambda(u^2 b)\) using the preceding estimate and \(G_\lambda(v)=O(v^2)\). Minimizing the resulting quadratic lower bound in \(b\) gives the claimed \(O_\lambda(u^4)\) error.
\end{proof}

On every compact subinterval of \((0,1/4)\) we consequently have
\[
 0\le36^jG_\lambda(t6^{-j})-P_\lambda(t)
       =O_\lambda(t^4\,36^{-j})
\]
for all sufficiently large \(j\), by summing a geometric series. In particular \(P_\lambda\) is continuous, and \(P_\lambda(t)\le P(t-)\).
Also, writing \(R_\lambda(u)=G_\lambda(u)/u^2\), \eqref{eq:bellman} expresses \(R_\lambda(u)\) as a nonnegative split cost plus a weighted average of \(R_\lambda(u/x_i)\). Following a child of minimum ratio, the argument grows by a factor between 5 and 7. It first exits \((0,\gamma)\) in \([\gamma,7\gamma]\). For \(u\in[1/24,1/4)\) a balanced split gives \(R_\lambda(u/6)\le R_\lambda(u)\), with \(u/6\in[1/144,1/24)\). Thus the infimum is attained on \([\gamma,1/24]\).

\step{Finite bounds at fixed penalty}
On each interval \([j/m,(j+1)/m]\), the function \(G_{\lambda,m}\) is the minimum of finitely many affine functions. For \(b\ge0\), \(G_{\lambda,m}(u)-bu^2\) is concave there. Thus a lower bound for \(G_\lambda(u)/u^2\) on a specified compact interval can be certified using \eqref{eq:finite} at mesh endpoints and the interval endpoints. The cutoff \(\gamma(\lambda)\) above is qualitative, and the number of finite systems can be very large.

\secname{Recovering hard codegree constraints}\label{sec:transfer}

We now prove the reverse inequality in \eqref{eq:dual}. Write
\[
 P_j(t)=36^j\Dp(t6^{-j}).
\]
The argument will also yield a rate in the mean for the convergence \(P_j\to P\). We give the details of the order of limits. Exceptionally small codegrees at a few pairs cannot simply be ignored when a hard minimum is required.

\begin{lemma}\label{lem:repair}
Let \(m\to\infty\), and let \(K\) be a sequence of \(\K\)-free systems of order \(m\).
\begin{enumerate}
\item If \(Z_{\beta m}(K)=o(m^3)\) and \(0<v<\beta\le1/4\) are fixed, then
\(6D(K)/m^3\ge\Dm(v)-o(1)\).
\item If \(0<\delta<1/4\), \(s\le m\), and \(R\) has at most \(\delta s\) vertices, then
\[
 D(K-R)\le(1+\delta)D(K)+O(\delta ms^2).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
For the first assertion only a proportion \(o(1)\) of pairs have codegree below \((v+\beta)m/2\). Sample \(h\) vertices, with \(h\to\infty\) sufficiently slowly that \(h^2\) times this proportion tends to zero. With high probability no such pair is sampled. The hypergeometric estimate from Lemma~\ref{lem:glue} ensures that all other sampled pairs have induced codegree at least \(v(h-2)\) with high probability. Some successful sample has density at least the density of \(K\) minus \(o(1)\). The lower limit defining \(\Dm(v)\) now applies along the sample sizes \(h\).

For the second assertion let \(r=|R|\), and give vertices of \(R\) weight \(y\) and all others weight 1. The polynomial
\[
 g(y)=(m+(y-1)r)^3/21-\sum_{e\in K}y^{|e\cap R|}
\]
is nonnegative for \(y\ge0\). For rational weights this follows by blowing up vertices into independent sets with sizes proportional to the weights and applying \eqref{eq:D}, and continuity covers real weights. On \(0\le y\le1+1/\delta\) one has \(g''(y)\le4mr^2/7\). Taylor's inequality at 1, first at \(1+1/\delta\) and then at 0, gives
\[
 -g'(1)\le\delta g(1)+O(mr^2/\delta),\quad
 g(0)\le g(1)-g'(1)+O(mr^2).
\]
Use \(r\le\delta s\) and \(g(1)=D(K)\), \(g(0)=D(K-R)\).
\end{proof}

\begin{prop}\label{prop:cut}
Fix a compact interval \(I\subset(0,1/4)\). Suppose \(t\in I\) is fixed, \(J\to\infty\), \(s=t6^{-J}n\to\infty\), and
\[
 D(H)=O(ns^2),\qquad Z_s(H)=o(ns^2).
\]
For \(0<\delta<1/20\) and integers \(k\) sufficiently large with \(6^{-k}\le\delta\),
\begin{equation}\label{eq:cut}
 P_{2k+1}((1-6\delta)t)\le
 \liminf\frac{6D(H)t^2}{ns^2}
 +O_I\left(\delta+\frac{1}{k\delta^2}\right).
\end{equation}
The constant also depends on the bound for \(D(H)/(ns^2)\). The limit is along the given sequence, with \(k,\delta\) fixed.
\end{prop}
\begin{proof}
Apply Proposition~\ref{prop:split} recursively down to order below \(N_0\), always using the partition and marking rule from its proof when splitting. For each node \(A\) write \(m_A\) for its order and \(e_A\) for its deficit minus the sum of the children's deficits. At a terminal node put \(e_A=D(A)\).
Then \(\sum_A e_A=D(H)\) and each \(e_A\ge0\).
A vertex chosen uniformly from the root follows its unique path until it is deleted or reaches a terminal node. Its expected sum of \(e_A/(m_A s^2)\) along the path equals \(D(H)/(ns^2)=O(1)\). Call the actual sum \(B\).

\step{Sizes up to the selected depth}
An entrance at depth \(\ell\) is the node just after the \(\ell\)-th split on a path. Deletions do not increase depth. Let \(M_\ell=n6^{-\ell}\), \(L=6^k/(2t)\).
Until the first node smaller than \(Ls\), inclusive, or depth \(J-k\), whichever comes first, one has at the current depth \(\ell\)
\begin{equation}\label{eq:track}
 |m_A-M_\ell|\le C s\sqrt B+\frac{Bs}{aL}.
\end{equation}
Indeed at a split the previous signed size error is divided by six and the child deviation \(u_i\) is added. The sum of squares of the selected deviations is at most \(8Bs^2\) by \eqref{eq:split}. Cauchy--Schwarz with the geometric multipliers gives the first term. Each earlier deletion contributes at least \(aL/s\) to \(B\) and alters the size by one, which gives the second term.

For a sufficiently small absolute \(b>0\) depending on \(a\), if \(B\le b\delta^2 L^2\), the bound is at most \(\delta Ls\). Since \(M_\ell\ge2Ls\) up to the desired depth, the small-order stop cannot occur. The probability of exceeding this bound on \(B\) is \(O(1/(\delta^2L^2))\). The probability that the sampled vertex itself is deleted at order at least \(Ls\) is at most \(D(H)/(anL^2s^2)=O(L^{-2})\).
It follows that at each \(\ell\le J-k\), entrances satisfying \(|m_A-M_\ell|\le\delta M_\ell\) account for all but \(O(1/(\delta^2 L^2))\) of the root mass. Here and below a collection of disjoint sets has mass equal to the sum of its orders divided by \(n\).

\step{External completions}
At a deletion node \(U\) give each surviving vertex one unit. At a split node \(U\) give vertex \(x\) as many units as its degree in the marked-pair graph of that split. Denote these charges by \(\beta_{U,x}\) and sum them over strict ancestors of an entrance \(A\) to obtain \(b_{A,x}\) for \(x\in A\). Then
\begin{align}
 m_U\sum_x\beta_{U,x}&\le C e_U,\label{eq:charge}\\
 d_A(x,y)&\ge d_H(x,y)-b_{A,x}-b_{A,y}\qquad(x,y\in A).\label{eq:loss}
\end{align}
For the first inequality use the deletion cost or the \(O(M/m_U)\) marked-pair bound and \eqref{eq:split}. For the second, any completion lost when \(x,y\) stay in the same child of a split produces a two-class extra edge. At least one of its two cross pairs is marked, and distinct lost completions charge distinct pairs. A deletion loses at most one completion.

For a fixed ancestor \(U\) and a surviving vertex, the orders of subsequent entrances containing that vertex have sum at most \(C m_U\), since each new split reduces order by a factor at least five. Interchange the sums in \eqref{eq:charge} to get
\[
 \sum_{\ell\ge1}\ \sum_{A\text{ entering at }\ell}
 \frac{m_A}{n}\frac{\sum_{x\in A}b_{A,x}}{s^2}
 \le\frac{C}{ns^2}\sum_U e_U=O(1).
\]
Consequently at some depth \(J-2k\le\ell<J-k\) the corresponding inner sum is \(O(1/k)\). Discard entrances failing the size condition or having \(\sum_xb_{A,x}>\delta^2s^2\). Their combined mass, including paths already lost, is \(O_I(1/(k\delta^2))\).

\step{Passing to a hard threshold}
Write \(r=J-\ell\), so \(k\le r\le2k\). Retained sizes are within \(\delta M_\ell\) of \(M_\ell=6^rs/t\). In each retained node delete the set \(R_A=\{x:b_{A,x}>\delta s\}\), of size at most \(\delta s\). Write \(K_A=A-R_A\) and \(m'_A=|K_A|\). Then \(m'_A\ge(1-2\delta)M_\ell\) and \eqref{eq:loss} gives
\[
 \sum_A Z_{(1-3\delta)s}(K_A)\le Z_s(H)=o(ns^2).
\]
For fixed \(k\), the \(m'_A/s\) are bounded above and below by positive constants independent of \(J\). Thus we may discard another \(o(1)\) of the mass and assume \(Z_{(1-3\delta)s}(K_A)=o((m'_A)^3)\) uniformly. This follows by Markov's inequality with a cutoff tending to zero sufficiently slowly. Now
\((1-3\delta)s/m'_A\ge(1-4\delta)t6^{-r}\).
Apply Lemma~\ref{lem:repair} with \(\beta=(1-4\delta)t6^{-r}\) and \(v=(1-6\delta)t6^{-r}\). There are only finitely many possible \(r\), so the resulting bound holds uniformly by taking a worst sequence of retained nodes. With \(w=(1-6\delta)t\), interlacing in Theorem~\ref{thm:profile} yields
\[
 \frac{6D(K_A)}{(m'_A)^3}\ge\Dm(w6^{-r})-o(1)
 \ge36^{-r}P_{2k+1}(w)-o(1).
\]
Summing the second part of Lemma~\ref{lem:repair} gives
\(\sum_A D(K_A)\le(1+\delta)D(H)+O(\delta ns^2)\).
For the reverse estimate, use
\((m'_A)^2 36^{-r}\ge(1-2\delta)^2s^2/t^2\)
and \(\sum_A m'_A/n\ge1-O_I(\delta+1/(k\delta^2))-o(1)\).
Combining the bounds and using \(P_{2k+1}(w)\le(16/5)w^2\) proves \eqref{eq:cut}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:dual}]
Choose \(\lambda_i\to\infty\), then \(J_i\ge i\) so that \(36^{J_i}G_{\lambda_i}(t6^{-J_i})\) differs from \(P_{\lambda_i}(t)\) by at most \(1/i\). Finally take \(n_i\) sufficiently large to make \(36^{J_i}\abs{G_{\lambda_i,n_i}(t6^{-J_i})-G_{\lambda_i}(t6^{-J_i})}\) at most \(1/i\) and \(s_i=t6^{-J_i}n_i\to\infty\). The optimizers satisfy \(D=O(n_i s_i^2)\) and \(Z_{s_i}=O(n_i s_i^2/\lambda_i)\). In \eqref{eq:cut} the lower limit on the right is at most \(\sup_\lambda P_\lambda(t)\). First let \(k\to\infty\) for fixed \(\delta\), then \(\delta\downarrow0\). This gives \(P(t-)\le\sup_\lambda P_\lambda(t)\). The reverse inequality was proved above. Right-continuity of \(P\) gives the second identity.

For the minimum identity take a full period \(I=[b,6b]\subset(0,1/4)\). The functions \(P_\lambda(t)/t^2\) are continuous on \(I\) and increase with \(\lambda\). The supremum of their minima equals the minimum of their pointwise supremum by compactness, using nested closed sublevel sets. Also
\[
 \min_{t\in I} P_\lambda(t)/t^2=\inf_{0<u<1/4}G_\lambda(u)/u^2
\]
by scaling and the balanced split. The minimum of \(P(t-)/t^2\) on a full period equals the infimum of \(P(t)/t^2\), since each left limit is approached from within the domain and \(P(t-)\le P(t)\). This proves \eqref{eq:minmax}.
\end{proof}

\begin{cor}\label{cor:lone}
On every compact interval \(I\subset(0,1/4)\),
\[
 \|P_j-P\|_{L^1(I)}=O_I(j^{-1/3}).
\]
The same rate holds after division by \(t^2\). Moreover \(P\) is continuous if and only if the increasing convergence \(P_\lambda\to P\) is uniform on a full period.
\end{cor}
\begin{proof}
For fixed \(t\), take systems attaining the hard finite maxima along a diagonal with \(6D(H)t^2/(ns^2)\to P(t)\), \(s\to\infty\), \(s=t6^{-J}n\). They satisfy \(Z_s(H)\le 2(s/n)\binom n2=o(ns^2)\). Apply Proposition~\ref{prop:cut} with \(\delta=k^{-1/3}\) for sufficiently large \(k\). The integrals over \(I\) of \(P_{2k+1}(t)\) and \(P_{2k+1}((1-6\delta)t)\) differ by \(O_I(\delta)\) by a change of variables and the uniform bound. Use \(P_j\downarrow P\) to pass from odd indices to all indices. The continuity criterion follows from \eqref{eq:dual} and Dini's theorem, using integer multipliers.
\end{proof}

\secname{Continuity and the unrestricted asymptotic expansion}\label{sec:continuity}

The loss of a small fraction of the threshold in Proposition~\ref{prop:cut} initially gives only a left-limit formula. To cross the threshold we will preserve almost all external witnesses of low pairs in one selected piece. The cost is controlled by the deficit spent above that piece. The new system has some edges meeting exactly two blocks.

\begin{thm}\label{thm:continuous}
The function \(P\) is continuous on \((0,1/4)\). Consequently \(\sup_\lambda P_\lambda(t)=P(t)\), and the convergence of both \(P_j\downarrow P\) and \(P_\lambda\uparrow P\) is uniform on compact subintervals. The continuous function \(\rho(t)=P(t)/t^2\), extended to \(t>0\) by \(\rho(t/6)=\rho(t)\), satisfies
\begin{equation}\label{eq:full}
 \Delta_\pm(c)=c^2\rho(c)+o(c^2)\qquad(c\downarrow0).
\end{equation}
In particular the same expansion holds for \(2/7-f(c)\).
\end{thm}

\subsection{Selecting one piece at a putative jump}

Fix \(0<t<1/4\), and write \(L_-=P(t-)/(6t^2)\). The normalizations below are for the unscaled deficit \(D\). We need a piece whose size is controlled to additive error \(o(s)\), not just relative error \(o(1)\).

\begin{lemma}\label{lem:piece}
There are sequences of pieces \(A\) of order \(m\) inside \(\K\)-free systems \(H\), integers \(r\to\infty\), and parameters \(u=t6^{-r}\), \(s\to\infty\), such that
\begin{equation}\label{eq:piece}
 \delta_2(H)\ge s-2,\quad m=s/u+o(s),\quad
 D(H[A])\le (L_-+o(1))ms^2 .
\end{equation}
The vertices outside \(A\) can be grouped in sets \(U_d\), \(d\ge1\), with subsets \(S_z\subseteq A\) for \(z\in U_d\), so that
\begin{align}
 &|U_d|\le 2\cdot6^d m,\qquad
 \sum_{d\ge1}6^d m\sum_{z\in U_d}|S_z|=o(ms^2), \label{eq:requests}\\
 &x,y\in A,\ z\notin A,\ xyz\in H
       \quad\Longrightarrow\quad \{x,y\}\cap S_z\ne\varnothing. \label{eq:cover}
\end{align}
The choices can be made with arbitrarily large orders for each fixed stage of the sequence, with \(r\) in a prescribed finite range at that stage.
\end{lemma}
\begin{proof}
Choose \(k\to\infty\), \(\delta=k^{-1/3}\), and \(t_k<t\) with \(0<t-t_k\le6^{-3k}\). For each \(k\) take the diagonal hard sequence used in Corollary~\ref{cor:lone} at \(t_k\). Thus \(J\to\infty\), \(s=t_k6^{-J}n\to\infty\), and
\(D(H)/(ns^2)\to P(t_k)/(6t_k^2)\). We take the order limit at each fixed \(k\) before letting \(k\) grow. All vanishing estimates below can equivalently be achieved by taking the order sufficiently large at that stage.

Use the depth \(\ell\) chosen in Proposition~\ref{prop:cut}, so \(r=J-\ell\in[k,2k]\). Let \(E\) be the sum of the costs \(e_U\) above this entrance frontier, including any paths that terminated before it, so
\[
 D(H)=E+\sum_{A\text{ entering at }\ell}D(H[A]).
\]
In the proof of \eqref{eq:cut}, the upper bound on the sum after trimming can use \((1+\delta)(D(H)-E)\) in place of \((1+\delta)D(H)\). The lower bound uses \(P_{2k+1}((1-6\delta)t_k)\ge P((1-6\delta)t_k)\). It follows that
\[
 \frac{6t_k^2 E}{ns^2}\le
 P(t_k)-P((1-6\delta)t_k)+O(\delta+1/(k\delta^2))+o_n(1).
\]
Both profile values tend to \(P(t-)\), so \(E=o(ns^2)\).

For a uniform root vertex the expected path budget restricted to these earlier nodes is \(E/(ns^2)=o(1)\). Therefore, outside \(o(1)\) of the root mass, the restricted budget is \(o(1)\), and \eqref{eq:track} gives size error \(o(s)\) simultaneously at all ancestors up to the frontier. The probability of deletion before the frontier is \(o(1)\) as in the proof of Proposition~\ref{prop:cut}. In particular the order of an entrance is \(6^rs/t_k+o(s)=s/u+o(s)\).

For each entrance \(A\), let \(W_A=\sum_{U\text{ strict ancestor of }A}m_U\sum_{x\in A}\beta_{U,x}\) with the charges from \eqref{eq:charge}. The entrances are disjoint, whence \(\sum_AW_A\le C E\). Outside another \(o(1)\) of the mass we have \(W_A=o(m_A s^2)\). Among the remaining entrances select one of minimum \(D(H[A])/(m_A s^2)\). The sum of their deficits is at most \(D(H)\) and their total mass is \(1-o(1)\), proving \eqref{eq:piece}.

When \(z\) leaves the path at an ancestor \(U\) after \(j\) splits and before the next split is completed on the path, put \(z\) in \(U_d\) for \(d=\ell-j\). This includes vertices in the other children at that next split. For a deleted vertex put \(S_z=A\), and otherwise let \(S_z\) be the vertices of \(A\) forming marked pairs with \(z\) at that split. The two-class observation in Proposition~\ref{prop:split} proves \eqref{eq:cover}. All ancestor orders at this depth are between \(6^d m/2\) and \(2\cdot6^d m\) by the simultaneous size control. The sets of departing vertices are disjoint within a depth. These facts and the bound on \(W_A\) prove \eqref{eq:requests}.
\end{proof}

\subsection{Reproducing the external completions}

We describe explicitly how to use an auxiliary tournament block. This will also specify which interactions between different levels of the construction are allowed.

\begin{lemma}\label{lem:transport}
Suppose \eqref{eq:piece}--\eqref{eq:cover} hold, with \(L_-\) replaced by any fixed \(L\). Then \(P(t)\le6t^2 L\).
\end{lemma}
\begin{proof}
Fix \(B=6^p\), \(p\ge1\), and \(0<\xi<1/10\). All estimates are first taken for these constants fixed. We will construct a balanced tree of groups of \(B\) blocks. In each group \(B-1\) blocks will be copies of most of \(A\), and one block will supply auxiliary vertices. Its size will absorb the small discrepancy of the other blocks.

\step{Truncation}
Take the least \(D_0\ge1\) with \(6^{D_0}\ge \xi^{-2}u^{-2}\). For \(x\in A\) let \(b_x\) count the \(z\) in levels \(d>D_0\) with \(x\in S_z\). From \eqref{eq:requests},
\[
 \sum_{x\in A}b_x=o(s^2/6^{D_0}).
\]
Remove all \(x\) with \(b_x>\xi us/10\). Their number is \(o(\xi us)\). Write \(A'\) for the remaining set, \(m'=|A'|\), and \(K=H[A']\). We have \(m'=s/u+o(s)\) and \(D(K)\le (L+o(1))m's^2\), since deleting one vertex can increase the deficit by at most \(m^2\), and \(us\,m^2=O(ms^2)\).
For \(x,y\in A'\), let \(N(x,y)\) count witnesses \(z\in\bigcup_{d\le D_0}U_d\) with \(xyz\in H\). For large stages,
\begin{equation}\label{eq:almost}
 d_K(x,y)+N(x,y)\ge s-\xi us/3 .
\end{equation}
Indeed losses are at most \(2+b_x+b_y+|A\setminus A'|\), and \(us\) may be taken arbitrarily large at each stage.

\step{Tree and sizes}
Choose an integer \(h_0>p+1\) depending only on \(B\), large enough that \(6^{h_0-1}\ge 10^5 B\). Put \(h=D_0+h_0\). Use \(h\) levels of the \(J\)-construction, with \(6^h\) bottom blocks. Every subtree of the last \(p\) levels is one group of \(B\) blocks. In each group take \(B-1\) ordinary blocks of order \(m'\) filled with \(K\), and one auxiliary block of order
\[
 m_B=\left\lfloor B(1-\xi u)s/u\right\rfloor-(B-1)m'.
\]
Let \(\bar m\) be the average block order in a group. Then \(m_B=m'+O_B(\xi s)+o_B(s)\), and the new order is \(n'=6^h\bar m\). The hard threshold we must meet at parameter \(t6^{-(r+h)}\) is at most
\begin{equation}\label{eq:target}
 t6^{-(r+h)}n'=u\bar m\le (1-\xi u)s .
\end{equation}
All blocks have order \((1+o(1))m\).

Fill each auxiliary block by balanced \(J\)-splits to a common depth giving terminal sets of sizes between \(9s\) and \(61s\), possible for large stages by taking \(\lfloor\log_6(m_B/(10s))\rfloor\) levels. In each terminal set choose a tenth of the vertices, rounded down, as a set \(Z\), and call the rest \(W\). Use cyclic triangles of a fair tournament on the terminal set. We may choose the tournament so that all pair codegrees in it exceed \(s\) and every \(z\in Z\) points to at least \(s\) vertices of \(W\). This follows by concentration, or by a union bound at each fixed stage. Every auxiliary block has at least \(m/20\) available vertices in the union of its \(Z\)'s. Vertices in \(W\) will never act as helpers.

\step{Assigning the helpers}
At every internal node of the \(h\)-level tree pair the six children by a fixed perfect matching. For an ordinary block \(A_0\) and level \(1\le d\le D_0\), ascend \(d+h_0\) steps from \(A_0\). In the child matched to the one containing \(A_0\), take forty distinct helper vertices for each old witness \(z\in U_d\). Use only vertices of \(Z\). The matched child contains \(6^{d+h_0-1}/B\) auxiliary blocks. By \eqref{eq:requests} and the choice of \(h_0\) there are enough helpers to make the assignment injective for this \(A_0,d\). Different levels for the same \(A_0\) use disjoint subtrees. The same helper can be used for different ordinary blocks.

This assignment has two useful consequences. Two different auxiliary blocks serving a fixed ordinary block cannot form a template triple of blocks together with it. At different distances the closer block lies in the same child as the ordinary block at the larger split. At equal distance the two auxiliary blocks lie in the same matched child. By symmetry of the matching, two ordinary blocks served by one auxiliary block have the same exclusion property with it.

\step{Orientations and edits}
For each assigned helper \(z'\) and ordinary block \(A_0\), identify \(A_0\) with \(A'\) and independently include each point of \(S_z\cap A'\) in a center set \(X\) with probability \(1/10\). Use independent choices for different assignments. Mark all cross pairs \(xz'\) with \(x\in X\), and remove all outer template edges containing any marked pair. Add the following two kinds of edges.
\begin{enumerate}
\item Add \(xyz'\) when \(x\in X,\ y\in A_0\setminus X,\ xyz\in H\) under the identification.
\item Add \(xz'w\) when \(x\in X\), \(w\in W\) in the same terminal set as \(z'\), and \(z'\to w\) in its tournament.
\end{enumerate}
The set \(X\) is specific to the assignment. For each old witness of a pair in \eqref{eq:almost}, each of the forty trials succeeds in the first rule with probability at least \(0.09\), by \eqref{eq:cover}. For a fixed pair the trials are independent. With high probability all ordinary pairs gain at least \(N(x,y)-\xi us/3\) witnesses and all center sets have size at most \(m'/5\). Indeed the mean gain is at least \(3.6N(x,y)\), and when \(N(x,y)\ge\xi us/3\) the failure probability is exponentially small in \(\xi us\). For the center sizes use a binomial tail bound. At each fixed stage \(u,h,r\) are fixed or range over finite sets, and the order can be taken large enough for a union bound. Fix such choices.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.93,vert/.style={circle,fill=white,draw=navy,minimum size=19pt,inner sep=1.5pt,text=navy}]
\draw[fill=teal!4,draw=teal!55,rounded corners=4pt] (0,0) rectangle (5.1,3.15);
\draw[fill=navy!3,draw=navy!55,rounded corners=4pt] (6.0,0) rectangle (11.1,3.15);
\node[teal,font=\small\sffamily] at (2.55,2.8) {Ordinary block};
\node[navy,font=\small\sffamily] at (8.55,2.8) {Auxiliary tournament leaf};
\coordinate (x) at (3.85,1.98);
\coordinate (y) at (1.45,0.68);
\coordinate (z) at (7.25,0.68);
\coordinate (w) at (9.65,1.98);
\fill[teal!19] (x)--(y)--(z)--cycle;
\fill[navy!16] (x)--(w)--(z)--cycle;
\draw[teal,thick] (x)--(y)--(z);
\draw[navy,thick] (x)--(w);
\draw[navy,thick,-{Latex[length=2.2mm]},shorten >=11pt] (z)--(w);
\draw[thick,dashed,red!70!black] (x)--(z);
\node[vert] at (x) {\(x\)};
\node[vert] at (y) {\(y\)};
\node[vert] at (z) {\(z'\)};
\node[vert] at (w) {\(w\)};
\node[font=\small,teal] at (2.63,2.05) {\(x\in X\)};
\node[font=\small,teal] at (2.74,0.23) {\(y\notin X\)};
\node[font=\small,navy] at (8.65,0.24) {\(z'\in Z\)};
\node[font=\small,navy] at (8.35,2.34) {\(w\in W\)};
\end{tikzpicture}
\caption{The two new edges share the marked pair \(xz'\). The first restores a completion of \(xy\). The second supplies completions for \(xz'\) itself after removal of the outer template edges through that pair.}
\end{figure}

\step{Checking four vertices}
With four distinct bottom blocks the system is a subgraph of the outer template. Within one block its original system is unchanged. We check all remaining multiplicities.
\begin{itemize}
\item For three vertices in one ordinary block and a helper, the new link is a bipartite subgraph of the old link of \(z\). It cannot make three edges together with an internal triple of \(K\). For three in an auxiliary block and one ordinary vertex, the new link uses only arcs \(Z\to W\) within terminal sets. Two incident such arcs preclude a cyclic triangle on their three vertices. There is no triangle in the new link. Other cases of multiplicity \(3+1\) have no new edge.
\item With two vertices in each of two blocks, only an ordinary and an auxiliary block can contribute. With two helpers only the first rule contributes, at most twice. With one helper and one vertex in \(W\), two edges of the second rule would require both ordinary vertices to be centers for that helper, excluding the first rule.
\item With one repeated block and two single blocks, there are at most two outer template edges. If one edge uses the repeated block twice, one of the two possible outer edges is removed because the added edge contains a marked pair joining the repeated block to a single block. If two edges use the repeated block twice, the matching exclusions above forbid both outer edges. For a repeated ordinary block use the first exclusion, and for a repeated auxiliary block use its reciprocal.
\end{itemize}
This proves \(\K\)-freeness.

\step{Checking pairs}
Pairs in ordinary blocks meet \eqref{eq:target} by \eqref{eq:almost} and the gain estimate. Pairs in auxiliary blocks retain at least \(s\) completions by construction. Marked pairs have at least \(s\) completions by the second rule. For any unmarked pair in different blocks, there is a whole third bottom block of template completions. Each endpoint is marked to at most a fifth of that block, since centers occupy at most a fifth of any ordinary block for a given helper and at most a tenth of an auxiliary block consists of helpers. Thus at least three fifths of that block survives, more than \(s\) for large stages.

\step{Cost}
Before the pair edits the ordinary parts contribute at most \((L+o(1))n's^2\) to \(D\). The auxiliary parts contribute \(O(n's^2/B)\), with an absolute implied constant. Indeed their terminal sets have order \(O(s)\) and hence total deficit \(O(m_Bs^2)\) per auxiliary block. Rounding at a balanced split of order \(y\) costs \(O(y)\) by the cubic expansion, giving \(O(m_B\log(m_B/s))\) in all, negligible at fixed stage as the orders grow. The splits above the groups are exactly balanced. The last \(p\) outer levels contribute \(O_B(\xi^2)n's^2+o_B(n's^2)\) by the same expansion, since every child deviation is \(O_B(\xi s)+o_B(s)\).

Each marked pair for a request at level \(d\) costs at most \(O_B(6^d m)\) deleted edges, the size of the ancestor at distance \(d+h_0\). The number of such pairs in one ordinary block at that level is at most \(40\sum_{z\in U_d}|S_z|\). By \eqref{eq:requests} this costs \(o_B(ms^2)\) per ordinary block in total, even if all gains from the added edges are ignored. Consequently the final system \(H'\) satisfies
\[
 \frac{D(H')}{n's^2}\le L+O(1/B)+O_B(\xi^2)+o_B(1).
\]
For fixed stage take an unbounded sequence of orders with the same \(r,h\), possible by finite choice. Use \(P(t)\le36^{r+h}\Dm(t6^{-(r+h)})\) and \(t6^{-(r+h)}n'/s\to1-\xi u\) at that stage. The finite density normalization error vanishes. Now send the stage to infinity so \(u\to0\), then \(\xi\downarrow0\) for fixed \(B\), and finally \(B\to\infty\). This proves \(P(t)\le6t^2 L\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:continuous}]
Apply the last lemma to the pieces from Lemma~\ref{lem:piece}. It gives \(P(t)\le P(t-)\). Monotonicity and right-continuity prove continuity on the open interval. Theorem~\ref{thm:dual} gives the penalty assertion. For \(P_j\), the functions are monotone in \(t\) and their pointwise limit is continuous. A finite mesh on any compact interval gives uniform convergence, as in Section~\ref{sec:limits}. The lower-limit sequence is squeezed between \(P_j\) and \(P_{j+1}\). Write any sufficiently small \(c\) as \(t6^{-j}\) on a fixed compact full period and divide by \(t^2\) to obtain \eqref{eq:full}.
\end{proof}

\begin{cor}\label{cor:rigid}
Let \(c_i\to0\), \(s_i=c_i n_i\to\infty\), and suppose \(\K\)-free systems \(H_i\) of order \(n_i\) satisfy
\[
 \delta_2(H_i)\ge s_i-2,\qquad
 6D(H_i)/(n_i s_i^2)=\rho(c_i)+o(1).
\]
Then \(H_i\) admits a partition into six classes of sizes \(n_i/6+o(s_i)\) with \(o(n_i s_i^2)\) wrong triples. More generally, write \(c_i=t_i6^{-J_i}\) on a fixed compact full period. In the recursion of Proposition~\ref{prop:cut}, the total deficit spent strictly before the entrance frontier at depth \(J_i-r_i\) is \(o(n_i s_i^2)\) for every \(r_i\to\infty\), \(r_i\le J_i\).
\end{cor}
\begin{proof}
By Theorem~\ref{thm:tail} at \(2s_i\), \(T_{2s_i}(H_i)=O(n_i s_i^2)\). Each pair of codegree below \(s_i\) contributes at least \(s_i\) to this quantity, so there are \(O(n_i s_i)\) such pairs. Each contributes at most two to \(Z_{s_i}\). Thus \(Z_{s_i}=o(n_i s_i^2)\).
Take a subsequence with \(t_i\to t>0\). For fixed \(k,\delta\), the proof of Proposition~\ref{prop:cut} works along this subsequence with threshold \(s_i\) and nominal sizes \(6^r s_i/t_i\). In the sampling step use the fixed lower argument \((1-6\delta)t6^{-r}\), which lies strictly below \((1-4\delta)t_i6^{-r}\) eventually. The bound for the spent cost \(E\) at the selected depth from Lemma~\ref{lem:piece} becomes
\[
 \limsup_i \frac{6t_i^2 E}{n_i s_i^2}
 \le P(t)-P((1-6\delta)t)+O(\delta+1/(k\delta^2)).
\]
The desired earlier frontier costs no more, since \(r_i\ge2k\) eventually. Send \(k\to\infty\), then \(\delta\to0\), and use continuity. At the top, each initial deletion before the first split costs at least \(a n_i^2/4\) while the order is at least \(n_i/2\). Hence only \(o(s_i^2/n_i)\) vertices are deleted, and \eqref{eq:split} gives the claimed size and error bounds on the survivors. Reinserting the deleted vertices arbitrarily preserves both orders of error.
\end{proof}

\subsection{A sufficient test for a nonconstant leading coefficient}
Here is a concrete remaining inequality. It involves only one fixed penalty and a compact interval. We do not know whether its hypothesis holds.

\begin{prop}\label{prop:test}
Let \(\gamma\) be any cutoff supplied by Lemma~\ref{lem:penrec} for \(\lambda=1/4\), or any smaller positive cutoff. If
\begin{equation}\label{eq:targettest}
 G_{1/4}(v)\ \ge\ \frac43 F_v(1)
      \qquad\text{for all }\gamma\le v\le7\gamma ,
\end{equation}
then
\[
 \rho(2/21)\ge7/12>4/7\ge\rho(1/24).
\]
\end{prop}
\begin{proof}
For \(0<v<\gamma\), if the inequality holds at all child arguments \(v/x_i\) of an optimal split, \eqref{eq:bellman} and homogeneity of \(F\) give
\[
 G_{1/4}(v)\ge Q_J(x)+\frac43\sum_i F_v(x_i)
 \ge \frac43 F_v(1)
 +\left(\frac34-\frac47\right)\sum_i(x_i-1/6)^2.
\]
Here we used \eqref{eq:jensen} at \(n=1\), \(6F_v(1/6)=F_v(1)\) for \(v<1/3\), and the bound on \(Q_J\) in Lemma~\ref{lem:penrec}. Every path of the recursion reaches \([\gamma,7\gamma]\) in finitely many steps, proving propagation down to zero. For \(v=(2/21)6^{-j}\), \eqref{eq:closed} has \(q/v=7/4\) and \(F_v(1)/v^2=7/16\). Thus \(\rho(2/21)\ge(4/3)(7/16)=7/12\) by \(G_{1/4}\le\Dm\). The other estimate was shown in Section~\ref{sec:limits}.
\end{proof}

For comparison, balanced recursive systems give \(G_{1/4}(v)\le(3/2)F_v(1)\) by Theorem~\ref{thm:tail}, since \(D(B_n)=o(n^3)\) for fixed \(v>0\).
Thus \eqref{eq:targettest} asks for at least eight ninths of that reference value. For a specified admissible cutoff the finite estimate \eqref{eq:finite} can give sufficient tests with a margin. For example one can subdivide at the sampling mesh and at all breakpoints of \(F_v(1)\) in the interval. On each subinterval \(F_v(1)\) is affine in \(v\) and the finite lower estimate is concave. The finite formulation in Section~\ref{sec:cap} will allow a partial verification by density.

\secname{A sharp separation for constructions with tournament blocks}\label{sec:blocks}

In this section a \emph{block construction} is a \(\K\)-free system with a partition into classes of size at least two, such that no edge meets exactly two classes and each class induces a subgraph of the cyclic triangles of some tournament. Triples meeting three classes are unrestricted except for \(\K\)-freeness. In particular they need not be complete on triples of classes or follow a recursive template. The restriction on singleton classes is essential, as singleton classes would make the definition vacuous. A single class is allowed.

Write \(R_{\mathcal B}^-(c)\) and \(R_{\mathcal B}^+(c)\) for the lower and upper limits of the minimum of \((2/7-e(H)/\binom n3)/c^2\) over these systems with \(\delta_2(H)\ge c(n-2)\). All limits in \(n\) are taken first. We use \(R_{\mathcal B}^\pm\) when either choice works.

\begin{thm}\label{thm:cusp}
There are absolute positive constants \(b,\epsilon_0\) such that
\begin{equation}\label{eq:circle}
 R_{\mathcal B}^-(c)\ge \frac47+
 b\,\operatorname{dist}\left(\log_6\frac1{4c},\mathbb Z\right).
\end{equation}
For every \(k\ge1\) and \(0<\epsilon<\epsilon_0\), with constants uniform in both parameters,
\begin{align}
 R_{\mathcal B}^\pm\left(\frac{1-\epsilon}{4\cdot6^k}\right)-\frac47
 &=\Theta(\epsilon),\label{eq:left}\\
 R_{\mathcal B}^\pm\left(\frac{1+\epsilon}{4\cdot6^k}\right)-\frac47
 &=\Theta\left(\max\{6^{-k},\epsilon^{2/3}\}\right).\label{eq:right}
\end{align}
At the right-hand parameters the unrestricted problem satisfies
\begin{equation}\label{eq:better}
 \frac{\Dp(c)}{c^2}\ \le\
 \frac47+\frac{76}{7}\epsilon+O(\epsilon^2),
 \qquad c=\frac{1+\epsilon}{4\cdot6^k}.
\end{equation}
Consequently for all sufficiently small positive \(\epsilon\), the two-rate construction has strictly higher limiting density than every block construction at these parameters.
\end{thm}

The theorem rules out optimizing the interpolation problem solely by altering the sizes, depths, or cross edges of tournament blocks. It does not imply that the unrestricted \(\rho\) is nonconstant.

\subsection{Weighted quotients}
A tournament on \(l\) vertices has at most \((l^3-l)/24\) cyclic triangles. Indeed each transitive triple has a unique source, and subtracting \(\sum_v\binom{d^+(v)}2\) from \(\binom l3\) and applying convexity gives the bound. Averaging the internal codegrees shows that any class of size \(l\ge2\) in our problem satisfies \(c(n-2)\le(l+1)/4\). For fixed \(c\) there are thus boundedly many classes. Pass to a subsequence with fixed class count and limiting masses \(x_i\ge t=4c\).

Choose one representative independently and uniformly in each class. The resulting transversal is a \(\K\)-free system \(F\). The expected sum of products of the three class sizes over its edges equals the number of crossing edges. Maximizing this finite weighted sum and taking a subsequence therefore bounds the limiting density from above by
\[
 6\sum_{ijk\in F}x_ix_jx_k+\frac14\sum_i x_i^3
\]
for some \(\K\)-free \(F\). We do not need a codegree condition on this quotient.

For weights \(w_i=x_i/t\ge1\), write \(z=\sum_i w_i=1/t\). Define
\begin{align}
 \mathcal E(F,w)&=\frac27\left(z^3-\sum_iw_i^3\right)
                -6\sum_{ijk\in F} w_iw_jw_k,\label{eq:weighted}\\
 \mathcal C(F,w)&=\mathcal E(F,w)+\frac1{28}\sum_i(w_i^3-w_i).\label{eq:cost}
\end{align}
The first expression is nonnegative for all nonnegative weights by \cite[Theorem 8.1]{BLPV}. Equivalently, fill each blown-up vertex by the balanced recursive model of limiting density \(2/7\) and use the ordinary Tur\'an bound.
The limiting normalized deficit of the block system is at least
\begin{equation}\label{eq:conversion}
 \frac47+\frac{16\mathcal C(F,w)}{z}.
\end{equation}
Conversely, when the quotient is a recursive \(J\)-construction and its leaves are filled with random tournaments, the expression is attained in the limit provided the sizes have strict codegree slack.

\begin{lemma}\label{lem:atoms}
There are constants \(z_0>6\) and \(b_0>0\) such that at order \(z\ge z_0\) at least one of the following holds.
\begin{enumerate}
\item \(\mathcal C(F,w)\ge b_0 z^2\).
\item The vertices of \(F\) can be partitioned into six nonempty sets of weights \(z_i\) with \(|6z_i/z-1|\le10^{-3}\), and
\begin{equation}\label{eq:atom-split}
 \mathcal C(F,w)\ \ge\ \sum_i\mathcal C(F_i,w|_{F_i})
                  +b_0 z\sum_i(z_i-z/6)^2,
\end{equation}
where \(F_i\) are the induced systems.
\end{enumerate}
\end{lemma}
\begin{proof}
If this fails, there is a sequence with \(z\to\infty\), \(\mathcal C=o(z^2)\) on which the second conclusion fails even with a coefficient tending to zero. The nonnegative last term in \eqref{eq:cost} implies \(\max w_i=o(z)\). For a vertex of weight \(w\) put \(d=\sum_{ij\text{ in its link}}w_iw_j\).
Removing this vertex decreases \(\mathcal E\) by
\[
 6w\left(\frac{z^2-zw}{7}-d\right).
\]
Since \(\mathcal E\ge0\) after removal and \(w\ge1\), it follows uniformly that \(d\ge(1/7-o(1))z^2\).

Replace each vertex by an independent class in proportions \(w_i/z\). For each finite quotient in the sequence, choose arbitrarily large integer approximations with total relative mass error tending to zero. The resulting systems have minimum vertex degree \((1/7-o(1))n^2\) or higher. Apply Lemma~\ref{lem:local} and the split calculation in Proposition~\ref{prop:split}. The copies of any one vertex must all be in the same part. Indeed two such copies have identical links on the other vertices. If they lie in different parts \(i,j\), take a template completion class \(k\) for \(ij\). On the rectangle of parts \(j,k\), excluding the two vertices, one link is almost full and the other almost empty by the uniform error bound. This contradicts equality of the links.

For clarity, in passing back to real weights we may instead use the fixed thresholds of Proposition~\ref{prop:split}, which hold for all sufficiently late terms and all sufficiently accurate integer approximations. The same rectangle argument holds with those thresholds, choosing the vertex-error tolerance for \emph{all} wrong triples as small as \(10^{-7}(n/6)^2\) in Lemma~\ref{lem:local}. For each such quotient take a constant subsequence of the finitely many assignments of vertices to parts. Divide the split inequality by \(n^3/6\) and rescale to order \(z\). The subtracted sums of individual weight cubes and the last term of \eqref{eq:cost} are additive under the partition. We get \eqref{eq:atom-split} with coefficient \(3/4\), a contradiction.
\end{proof}

Repeatedly split as in Lemma~\ref{lem:atoms} unless its first alternative holds or \(z<z_0\), at which point we stop. Each child has order between \(z/8\) and \(z/4\), so the tree is finite. At a node \(U\) use the notation \(z_U,\mathcal C_U\), and set \(b_U=\mathcal C_U-\sum_{V\text{ child of }U}\mathcal C_V\). These numbers are nonnegative and sum to the root cost.

\subsection{A phase estimate and an integral obstruction}
Set \(\psi(y)=\exp(2\pi\mathrm i\log_6 y)\) for \(y>0\). We claim that at every node
\begin{equation}\label{eq:phasecost}
 z_U|\psi(z_U)-1|\le C\mathcal C_U .
\end{equation}
At an internal node, let \(p_i=z_i/z_U\). The discrepancy in replacing \(z_U\psi(z_U)\) by the sum of its children's corresponding quantities is
\[
 z_U\left|1-\sum_i p_i\psi(p_i)\right|
 \le C z_U\sum_i(p_i-1/6)^2\le C' b_U .
\]
The first inequality follows by Taylor expansion at the uniform vector, since the constant term is zero and the linear term is proportional to \(\sum_i(p_i-1/6)\).
At a large terminal node the trivial bound \(2z_U\) suffices. At a bounded terminal node of order \(y<z_0\), let \(l\) be its number of vertices. Then
\(y-l\le14\mathcal C_U\) since \(w^3-w\ge2(w-1)\).
If \(l\) is a power of six, the derivative bound for \(\psi\) on \([1,z_0]\) proves the estimate. Otherwise the cost has a positive lower bound by compactness. There are finitely many quotient systems, and zero cost requires all weights equal to one and \(e(F)=(l^3-l)/21\), which by \cite[Theorem 1.4]{BLPV} forces \(l\) to be a power of six. Telescoping the complex differences over the tree proves \eqref{eq:phasecost}.

Since \(2|\sin(\pi y)|\ge4\operatorname{dist}(y,\mathbb Z)\), \eqref{eq:phasecost} and \eqref{eq:conversion} prove \eqref{eq:circle}. We also need the following stronger one-sided statement.
\begin{lemma}\label{lem:short}
For some absolute \(b_1>0\), every weighted system with \(w_i\ge1\) and \(s/2\le z<s\), \(s=6^j\), \(j\ge1\), satisfies \(\mathcal C(F,w)\ge b_1\).
\end{lemma}
\begin{proof}
First suppose \(z<z_0\). There are only finitely many relevant \(s\), and the number of vertices is at most \(s-1\). If costs approached zero, a subsequence would converge to unit weights with vertex count a power of six in \([s/2,s-1]\), impossible. Large terminal nodes already have cost bounded away from zero.
For an internal node of order \(z\in[s/2,s)\), \eqref{eq:phasecost} yields \(s-z\le C\mathcal C\), since \(0<\log_6(s/z)\le\log_6 2<1/2\). Its child sizes differ from \(s/6\) by at most \(C\mathcal C/6+\sqrt{\mathcal C/(b_0z)}\). Choose \(b_1\) smaller than the preceding terminal bounds and sufficiently small that this last expression is less than \(1/2\) whenever \(\mathcal C<b_1\). At least one child has size below \(s/6\), and it has size at least \((s/6)/2\). Its cost is at most the parent cost. Descending in this way is impossible, since at \(s=6\) it would require a nonempty child of size less than 1.
\end{proof}

\subsection{Proof of the two one-sided rates}
The lower bound on the left in \eqref{eq:left} follows from \eqref{eq:circle}. Taking \(k\) balanced template levels and filling all \(6^k\) leaves with random tournaments gives a normalized deficit \((4/7)(1-\epsilon)^{-2}\), proving the other direction.

For the right side put
\[
 z=\frac{6^k}{1+\epsilon},\qquad
 s=\min\{6^k,6^{\lfloor\log_6(\epsilon^{-2/3})\rfloor}\},
 \qquad d=k-\log_6 s,\qquad A=\mathcal C/z.
\]
Take \(\epsilon_0\) small enough that \(s\ge6\) and \(s/2>z_0\) whenever \(d>0\). We prove \(A\ge b_2/s\) with an absolute \(b_2>0\). For \(d=0\) this follows directly from Lemma~\ref{lem:short}.

Suppose \(d>0\). Follow a random path in the splitting tree, choosing a child with probability \(p_i=z_i/z_U\), and stop at depth \(d\), at a terminal node or at the first node smaller than \(s/2\), whichever occurs first. Denote the stopping node by \(V\) and its depth by \(h\). Then
\[
 \EE\sum_{U\ \mathrm{visited}}\frac{b_U}{z_U}\le A.
\]
Every step before stopping has
\(\abs{\log(6p_i)}^2\le C b_U/z_U^3\)
by \eqref{eq:atom-split}. Along any path the sum of the inverse squares of the orders \emph{before} stopping is \(O(s^{-2})\) by geometric decrease. Cauchy--Schwarz gives
\[
 \EE\left|\log\frac{z_V6^h}{z}\right|^2\le C A/s^2 .
\]
If \(A<b_2/s\), the probability that the absolute logarithm exceeds \(\epsilon/2\) is at most \(4Cb_2/(s^3\epsilon^2)\), which can be made less than \(1/4\) since \(s^3\epsilon^2\ge1/216\). A terminal stop before depth \(d\) at order at least \(s/2\) has probability at most \(2A/(b_0s)\) by its cost. This too is less than \(1/4\) if \(b_2\) is small. On the remaining event, of probability at least \(1/2\), the size estimate precludes premature stopping below \(s/2\), and at depth \(d\) gives
\[
 s/2\le \frac{s e^{-\epsilon/2}}{1+\epsilon}
       \le z_V\le\frac{s e^{\epsilon/2}}{1+\epsilon}<s .
\]
These disjoint nodes cover at least half of the root mass and have cost at least \(b_1\) each by Lemma~\ref{lem:short}. Hence \(A\ge b_1/(2s)\), a contradiction for small enough \(b_2\).

\step{Matching upper bound}
Use a slightly stronger target \(t'=(1+2\epsilon)6^{-k}\) in place of \(4c\) to leave slack. Measure masses in units of \(t'\) and split equally for \(d\) levels. Each resulting node has order \(s-\Delta=s/(1+2\epsilon)\), with \(0<\Delta\le2s\epsilon\). We may assume \(\Delta<1/2\).
Within such a node, whenever the current order is \(6^h-\Delta\) with \(h\ge2\), give five children order \(6^{h-1}\) and one child order \(6^{h-1}-\Delta\). Fill the five exact powers by balanced splits down to unit leaves. Continue in the deficient child until its order is \(6-\Delta\), which we leave unsplit. Use \(J\) at each split and random tournaments at all leaves.

At a split of order \(y\) on this one path, the cost contributed is \(O(y\Delta^2)\) by the expansion in Proposition~\ref{prop:split} (or by expansion of \(Q_J\) at equal parts). All other splits have zero cost. The terminal order \(6-\Delta\) contributes \(O(1)\). The total cost for each order-\((s-\Delta)\) subtree is \(O(1+s\Delta^2)=O(1)\) because \(s^3\epsilon^2\le1\). Thus the cost per unit mass is \(O(1/s)\). Each terminal block has mass at least \(t'>4c\), and any pair separating at a split has two whole completion classes of mass at least \(t'\) each. For fixed \(k,\epsilon\), rounding and concentration give hard feasibility for all sufficiently large orders. Converting the normalized bound at \(t'/4\) back to \(c\) multiplies it by \(((1+2\epsilon)/(1+\epsilon))^2=1+O(\epsilon)\). This proves \eqref{eq:right}.

\step{Strict improvement by allowing two-class edges}
Use \(k-1\) balanced levels, then apply Section~\ref{sec:upper} with \(q(p)=(1+\epsilon)/4\). The solution satisfies \(p=\epsilon/56+O(\epsilon^2)\). Take a slightly larger parameter for finite orders as before. The normalized deficit is at most
\[
 \frac{G(p)}{q(p)^2}
 =\frac{16}{(1+\epsilon)^2}\left(\frac1{28}+\frac{42}{56}\epsilon+O(\epsilon^2)\right)
 =\frac47+\frac{76}{7}\epsilon+O(\epsilon^2).
\]
Here \(G(p)\) denotes the polynomial from Section~\ref{sec:upper}, distinct from the penalty value \(G_\lambda\). Since \(\epsilon=o(\epsilon^{2/3})\), \eqref{eq:right} gives the strict separation. This completes the proof of Theorem~\ref{thm:cusp}.

\secname{A finite lower-tail inequality}\label{sec:cap}

We translate the interval test of Proposition~\ref{prop:test} into a statement about finite systems and identify the systems that remain to be tested.

\subsection{Ordered pairs and fractional selection}
Choose \(x,y\) independently and uniformly from a system \(H\) of order \(n\ge1\). For \(x\ne y\) put \(W_H(x,y)=d_H(x,y)/n\), and let \(W_H(x,x)=0\). Write
\[
 p_H=\EE W_H=\frac{6e(H)}{n^3},\qquad
 \pi_0=\frac27,\qquad \delta_H=\pi_0-p_H=\frac{6D(H)}{n^3}.
\]
For \(0\le m\le1\) define
\[
 h_H(v)=\EE\pos{v-W_H},\qquad
 I_H(m)=\min_{\substack{0\le w\le1\\\EE w=m}}\EE(wW_H),\qquad
 S_{\lambda,H}(v)=\delta_H+3\lambda h_H(v).
\]
The weight \(w\) is a function of the ordered pair. Thus \(I_H(m)\) is an integral over mass \(m\), with no division by \(m\). For \(v\ge0\),
\[
 h_H(v)=\frac{2T_{vn}(H)}{n^3}=\frac{v}{n}+\frac{2Z_{vn}(H)}{n^3}.
\]
We use \(G_\lambda(v)=\inf_H S_{\lambda,H}(v)\) on the entire nonnegative axis. This agrees with the earlier definition wherever both are defined. Indeed at fixed order the extra term is \(3\lambda v/n\), so the infimum is at most the limit. Conversely, equal independent blow-ups preserve the distribution of \(W_H\), so the limit is at most each finite value. Putting a copy of \(H\) into each of the six equal parts of \(J\) divides the deficit by 36. Pairs across parts have normalized codegree \(1/3\) and those in one part have the law of \(W_H/6\). Consequently \(36G_\lambda(v/6)\le G_\lambda(v)\) for \(0\le v\le2\).

For \(0\le m\le1\) we have the elementary duality
\begin{equation}\label{eq:select-dual}
 I_H(m)=\sup_{v\ge0}\{mv-h_H(v)\}.
\end{equation}
The pointwise inequality \(w(v-W_H)\le\pos{v-W_H}\) gives one direction. For equality take all pairs below a threshold, no pairs above it and just enough mass at equality. The choices \(v=0,1\) cover the two extreme masses.

Let \(\mathcal Q=\{6^{-j}:j=0,1,\ldots\}\) and write
\[
 \ell_q(v)=\frac23qv-\frac4{21}q^2,\qquad
 M(v)=\sup_{q\in\mathcal Q}\ell_q(v)=\frac43F_v(1).
\]
The last identity follows by comparing successive lines and using~\eqref{eq:closed}. For \(q<1\) the interval on which \(\ell_q\) attains the supremum is \([q/3,2q]\). For \(q=1\) it is \([1/3,\infty)\). The identity at zero follows by continuity. By~\eqref{eq:select-dual}, the inequality \(S_{1/4,H}(v)\ge\ell_q(v)\) for every \(v\ge0\) is equivalent to
\begin{equation}\label{eq:finite-test}
 I_H(8q/9)\le\frac43\delta_H+\frac{16}{63}q^2 .
\end{equation}

\begin{prop}\label{prop:equiv}
Let \(\gamma\) be as in Proposition~\ref{prop:test}. Then \eqref{eq:targettest} is equivalent to \eqref{eq:finite-test} for every finite system \(H\) and all \(q\in\mathcal Q\). It is also equivalent to \eqref{eq:finite-test} for every \(H\) at any one prescribed \(q_0\in\mathcal Q\) with \(q_0\le3\gamma\).
\end{prop}
\begin{proof}
Under \eqref{eq:targettest}, the proof of Proposition~\ref{prop:test} gives \(G_{1/4}\ge M\) on \([0,7\gamma]\). For \(0<v\le2\), choose \(d\) such that \(v6^{-d}\le7\gamma\). Balanced substitution gives
\[
 G_{1/4}(v)\ge36^d G_{1/4}(v6^{-d})
 \ge36^d\ell_{q6^{-d}}(v6^{-d})=\ell_q(v).
\]
For \(v>2\), the maximizing line has \(q=1\) and the constant selector \(w=8/9\) satisfies \eqref{eq:finite-test} since \(p_H\le2/7\). This proves the simultaneous statement. Conversely, suppose that only the test at \(q_0\) is known. At any \(v\in[\gamma,7\gamma]\), a maximizing \(q\) can be chosen with \(q\ge q_0\), since \(v\ge q_0/3\). In the preceding display take \(d\) with \(q6^{-d}=q_0\) and use the given test at \(v6^{-d}\).
\end{proof}

\begin{thm}\label{thm:cap}
Every finite \(\K\)-free triple system with
\[
 p_H\le p_\ast:=\frac{52609}{200000}=0.263045
\]
satisfies \eqref{eq:finite-test} for all \(q\in\mathcal Q\), or equivalently \(S_{1/4,H}(v)\ge M(v)\) for every \(v\ge0\).
\end{thm}

\subsection{A corrected pair statistic}

\begin{proof}[Proof of Theorem~\ref{thm:cap}]
Write \(p=p_H\), \(\delta=\delta_H\) and \(W=W_H\). The constant weight
\(8q/9\) gives \(I_H(8q/9)\le 8qp/9\). This suffices whenever
\[
 4q(1-q)\le (21+14q)\delta .
\]
For \(p\le p_\ast\) this covers \(q=1\) and \(q\le 1/36\). At \(q=1/6\)
the constant weight suffices up to \(P_0=11/42\). To go further, put
\[
 m=\frac4{27},\qquad A=P_0-9(p_\ast-P_0),\qquad
 B=p_\ast+\frac{40}{23}(p_\ast-P_0).
\]
The desired inequality at \(q=1/6\) becomes
\begin{equation}\label{eq:cap-hinge}
 h_H(v)\ \ge\ m(v-A)+\frac43(p-p_\ast).
\end{equation}
For \(v\le A\) the right side is nonpositive. For \(v\ge B\) it is at most
\(v-p\le h_H(v)\), since \(B-p_\ast=m(B-A)\). We will construct one weight
\(Z(x,y)\in[0,1]\) for which the affine function \(\EE[Z(v-W)]\) dominates
the right side at both endpoints. This implies \eqref{eq:cap-hinge}
throughout \([A,B]\), since \(Z(v-W)\le\pos{v-W}\) pointwise.

\step{The seven-vertex input}
Sample vertices independently and uniformly with replacement. Write \(X_{ijk}\)
for the edge indicator on positions \(i,j,k\), with repeated images giving
zero. The induced system on positions is \(\K\)-free even with repetitions,
since four positions with only three images can span at most two edges.
Take the first two positions as roots with images \(x,y\). The induced system
on the first six positions, up to permutations of the two roots and of the
four other positions separately, gives a flag \(F\). Let \(h_F\in\{1,2\}\)
count the distinct flags obtained when the roots are ordered. Write \(u_F\)
for the coefficient of the corresponding codegree term in the certificate
of Falgas-Ravry, Pikhurko, Vaughan and Volec~\cite[Lemma~2.8]{FR}, using the
rational data in~\cite{data}. Put
\[
 U(x,y)=\EE[u_F/h_F\mid x,y],\qquad \mu=\EE U .
\]
We use the following consequence of their identity
\begin{equation}\label{eq:cap-u}
 \EE(UW)\le \frac{\mu}{4}-\left(p-\frac14\right).
\end{equation}
Indeed, take equal independent blow-ups of \(H\) with class size tending to
infinity. Injective sampling on the blow-ups converges to the law above.
In identity (2.2) of~\cite{FR} the tight-path, positive semidefinite and slack
terms have nonnegative averaged values. Keeping the codegree terms gives
\(1-4p\ge\EE[U(4W-1)]\). Here the seventh position tests the root pair,
so \(\EE[4X_{127}-1\mid x,y]=4W-1\). The original sum uses one ordered
representative per orbit. By symmetry of \(W\), distributing its coefficient
equally over the \(h_F\) ordered types preserves the average. This establishes
\eqref{eq:cap-u} without a minimum codegree assumption.

\step{A five-vertex correction}
Let \(f\) be the analogous flag on the first five positions. There are 40
possibilities for \(f\). For the signed coefficients \(\tau_f\) given below set
\[
 \begin{gathered}T(x,y)=\EE[\tau_f\mid x,y],\qquad Z=\alpha U+T,\\
 (\alpha,c_A,c_B)=10^{-11}(301689882,1056825444,1433142003).\end{gathered}
\]
The certificate proves \(0\le Z\le1\) on every pair and, for \(v=A,B\),
\begin{equation}\label{eq:cap-gram}
 \alpha\left[(v-\tfrac14)\mu+p-\tfrac14\right]
     +v\EE T-\EE(TW)\ \ge\ m(v-A)+c_v(p-p_\ast).
\end{equation}
By \eqref{eq:cap-u} the left side is at most \(\EE[Z(v-W)]\).
Since \(p\le p_\ast\) and \(c_v\le4/3\), the right side is at least the
right side of \eqref{eq:cap-hinge}. This is the required endpoint comparison.
The advantage of the five-position correction is that the mixed moment
\(\EE(TW)\) uses just six positions.

\step{Exact verification of the four inequalities}
We give details of the finite certificate so that the calculation can be
reproduced independently of the semidefinite optimization used to find it.
In \texttt{bridge.json} the entries of \texttt{tau} are \(10^{11}\tau_f\).
For each orbit take the lexicographically least sorted list of edges and
sort these representatives lexicographically. The original six-position
coefficients in \texttt{solution-u} use edge count first and this order
within each count. The program \texttt{coefficients.py} checks the orientation
convention by reconstructing the entire \(905\times8157\) array of codegree
terms in~\cite{data}. On each seven-vertex system, sum over the 105 choices of
an unordered root pair and a distinct test position. Add
\((2/h_F)(4X-1)/210\) in row \(F\), where \(X\) tests the pair and \(F\)
uses all positions except the test position. The SHA-256 digest of the
resulting rational array agrees with that of the published \texttt{ineq\_codeg}.

Each matrix in \texttt{lo}, \texttt{hi}, \texttt{left} and \texttt{right}
is an integer factor. Write \(b_i\) for column \(i\) divided by \(10^9\).
For a specified root type take two independent, identically distributed
extensions of the fixed root images, with indices \(i,j\). The corresponding
block contributes zero if the type does not match. Otherwise
\[
 \EE[\langle b_i,b_j\rangle\mid\text{root images}]
    =\big\|\EE[b_i\mid\text{root images}]\big\|^2\ge0 .
\]
Thus we can subtract these inner products before checking each inequality
on the individual systems. All bit strings below use lexicographic order
on the indicated subsets, with the realized strings sorted lexicographically
to index the columns within each block.

For the two conditional inequalities, enumerate the 905 six-position
orbits with the first pair distinguished. Average over the \(2!\,4!=48\)
relabelings preserving that pair as a set. This averaging is valid at a
fixed pair since both \(U\) and \(T\) are symmetric. Put
\(z=\alpha u_F/h_F+\tau_f\) in each labeling. From \(z\) and \(1-z\)
subtract the respective sets of twelve blocks in \texttt{lo} and
\texttt{hi} as follows.
\begin{itemize}
\item The first block has roots \(1,2\) and extensions \(3,4\) and \(5,6\).
For an extension \(i,j\) use the two bits \(X_{12i},X_{12j}\) in increasing
order, followed by \(X_{1ij},X_{2ij}\).
\item The other eleven blocks correspond to the eleven labeled types on
\(1,2,3,4\) with at most two edges, ordered by their four edge bits.
For each extension \(i=5,6\) use the six bits \(X_{abi}\), \(1\le a<b\le4\).
\end{itemize}
For the endpoint inequalities, enumerate the 106 unrooted six-vertex systems
and average over all \(720\) labelings of each. In the left side minus
the right side of \eqref{eq:cap-gram} substitute
\[
 (p,\mu,\EE T,\EE(TW))\ \longleftarrow\
 \left(e/20,\ u_F/h_F,\ \tau_f,\ \tau_f X_{126}\right),
\]
where \(e\) is the number of edges in the system. The last substitution
uses independence of position six from the first five. At each endpoint
subtract the corresponding five blocks in \texttt{left} or \texttt{right}.
The first uses \(X_{123},X_{456}\) as the two indices with no roots.
The second is the two-root block described above. The last three are the
four-root blocks with the first \(0,1,2\) triples present, respectively,
and all other root triples absent.

The following are the minima of the averaged residuals, multiplied by
\(10^{10}\) and rounded down. The check in \texttt{bridge.py} uses
integer and rational arithmetic throughout.
\[
\begin{array}{c|rrrr}
 & Z & 1-Z & \eqref{eq:cap-gram}\ (v=A) & \eqref{eq:cap-gram}\ (v=B)\\
 \hline
 \text{Scaled minimum} &20561&20733&23338&23485
\end{array}
\]
Taking conditional expectations in the first two checks and full
expectations in the last two proves all four inequalities.
\end{proof}

In particular, any violation of \(S_{1/4,H}(v)\ge\sup_{q\in\mathcal Q}\ell_q(v)\)
requires \(p_H>p_\ast\). If \(\delta_H\ge1/1134\), it must violate the
\(q=1/6\) inequality. Indeed, at a violation we have \(v>0\) and a
maximizing \(q\) exists since \(\ell_q(v)\to0\) as \(q\to0\).
The constant weight excludes \(q=1\). Comparing adjacent lines now gives
\(q/3\le v\le2q\), so
\(\delta_H<\ell_q(v)\le8q^2/7\). For \(q\le1/36\) this is at most \(1/1134\).

\subsection{An obstruction on six positions}

Consider an exchangeable law on \(\K\)-free systems on six ordered positions,
with a mark \(W_{ij}\in[0,1]\) of finite support on each unordered pair.
Require \(p=\EE W_{12}\le\pi_0\), independence of the marked systems
induced on disjoint sets of positions, and the following two conditions.
\begin{enumerate}
\item For every event \(C\) determined by the marked system on the first
five positions,
\(\EE[(X_{126}-W_{12})\mathbf1_C]=0\).
\item Fix \(k\in\{0,\ldots,4\}\) common roots and a labeled marked type
on them. Use two disjoint ordered lists of \(h=\lfloor(6-k)/2\rfloor\)
new positions to extend the roots. The matrix of joint probabilities of
the two induced marked flags, restricted to that root type, is positive
semidefinite.
\end{enumerate}
Independent sampling from a finite system, with marks given by normalized
codegrees, satisfies these conditions by conditioning on the sampled
images of the roots. Define \(S(v)=\pi_0-p+\tfrac34\EE\pos{v-W_{12}}\).

\begin{prop}\label{prop:six-obstruction}
There is a law satisfying the stated conditions with \(p=263/1000\)
and \(\ell_{1/6}(p)-S(p)=23/18900\). For every integer \(L\ge0\) there
is also such a law with a strict violation at \(q=6^{-L-1}\) and
\(v=(263/1000)6^{-L}\).
\end{prop}
\begin{proof}
For the initial law put \(p_0=263/1000\) and make every mark equal to
\(p_0\). The table in \texttt{order6\_barrier.py} consists of 106 pairs
of an edge mask and a positive integer mass. Bits start at the least
significant bit in lexicographic triple order. Give each of the \(6!\)
relabelings its listed mass, retaining automorphism multiplicities, and
normalize. The resulting law has \(33\,652\) labeled outcomes. For each
of the 253 induced systems on the first five positions the script checks
that the mass-weighted sum of \(1000X_{126}-263\) is zero. This proves
the first condition and gives \(\EE X_{123}=p_0\). It also gives independence
for two disjoint triples by taking \(C\) on positions \(3,4,5\).
Every other disjoint pair of sets has one side of size at most two,
whose marked system is deterministic.

The script checks the 16 matrices of the second condition by integer
Schur complements, deleting a zero pivot only when its whole row vanishes.
For \(k=0,1,2\) the dimension and rank are respectively \((2,1),(2,1),(11,2)\).
For \(k=3\) the pairs are \((4,1),(7,4)\). For \(k=4\) they are
\((41,35),(26,20),(18,12)\) with multiplicities \(1,4,6\).
Since the penalty vanishes at \(v=p_0\), direct substitution gives
\[
 \ell_{1/6}(p_0)-S(p_0)=\frac{23}{18900},\qquad
 \frac{63}{64}\ell_{1/6}(p_0)-S(p_0)=\frac{1133}{1344000}.
\]

To iterate, independently assign each position a uniform class in \([6]\).
Inside each class use the corresponding marginal of an independent copy
of the law. Add triples across distinct classes according to \(J\) and
none across exactly two classes. Give cross pairs mark \(1/3\) and divide
internal marks by six. This preserves the four-vertex condition and
independence on disjoint sets. Given the first five class labels, the
sixth is uniform. A cross pair has two completion classes, while an internal
pair requires its own class and then satisfies the first condition by
marginalization. Averaging over class labels proves that condition.

For positivity fix the root classes and the marked root types in all
classes. In a class with \(r_i\) roots we may reserve \(h\) positions
on either side, since \(r_i+2h\le6\). The two-sided matrix there is a
marginal of a positive semidefinite matrix, hence positive semidefinite.
Take the tensor product over classes. On each side, average over the
independent class choices for its \(h\) new positions, reading only the
required initial segment in each class. Both sides use the same linear
map, so the resulting matrix is a congruence of the tensor product.
Summing over the root data compatible with a prescribed parent type
preserves positivity.

One step sends \(p\) to \(5/18+p/36\), hence divides the deficit by 36.
The smallest mark after \(L\) steps is \(p_0\,6^{-L}\). At the indicated
\(q,v\) the violation is therefore \((23/18900)36^{-L}\).
\end{proof}
The initial law cannot arise by sampling a real system, by
Theorem~\ref{thm:cap}. The obstruction concerns precisely the six-position
constraints stated above.

\secname{Supporting lines and finite witnesses}\label{sec:witness}

Proposition~\ref{prop:test} specifies both the penalty multiplier and the phases to compare. We first allow all three parameters to vary. The resulting criterion for nonconstancy involves a single order of finite triple systems and a single lower-tail mass. We then return to the prescribed phases and give a sufficient test with an explicit order bound.

\subsection{Propagation and exact scaling}

For each \(\lambda>0\), fix an admissible cutoff \(\gamma_\lambda\) from Lemma~\ref{lem:penrec}. Write \(G=G_\lambda\) and \(\gamma=\gamma_\lambda\) when \(\lambda\) is fixed. We use \(G(v)=\inf_H S_{\lambda,H}(v)\) on the whole half-line \(v\ge0\). In particular \(G\) is nondecreasing. The lower estimate for \(Q_J\) in the proof of Lemma~\ref{lem:penrec} gives the following consequence of \eqref{eq:bellman}. For \(0<v<\gamma\) there are \(x_1,\ldots,x_6\ge1/7\) with sum one such that
\begin{equation}\label{eq:support-split}
 G(v)\ge\sum_{i=1}^6
 \left[\frac34(x_i-1/6)^2+x_i^3G(v/x_i)\right].
\end{equation}

\begin{lemma}\label{lem:propagate-support}
Suppose \(0<g\le\gamma\), \(a\ge0\), \(0\le b\le9/16\), and \(7b\le6ag\). If \(G(v)\ge av-b\) for \(0<v\le7g\), then throughout this interval
\[
 G(v)\ge a6^{-k}v-b36^{-k}\qquad(k=0,1,\ldots).
\]
In particular \(P_\lambda(t)\ge at-b\) for \(0<t<1/4\).
\end{lemma}
\begin{proof}
For \(v\ge g\) the first line \(av-b\) dominates \(av/6-b/36\) by \(7b\le6ag\). For \(0<v<g\) each child argument in \eqref{eq:support-split} is at most \(7g\). On substituting the assumed bound, the contribution of a child of weight \(x\), with \(y=x-1/6\), is at least
\begin{equation}\label{eq:support-expansion}
 \frac34 y^2+avx^2-bx^3
 =\frac{av/6-b/36}{6}
 +y\left(\frac{av}{3}-\frac b{12}\right)
 +y^2\left(\frac34+av-b(x+1/3)\right).
\end{equation}
The last coefficient is nonnegative since \(x\le1\). The linear terms sum to zero. This proves the first step, and \(a/6,b/36\) satisfy the same hypotheses. Iterate, set \(v=t6^{-k}\) for large \(k\), and multiply by \(36^k\) before taking the limit.
\end{proof}

Define the conjugate and a cutoff for its slope by
\[
 B_\lambda(a)=\sup_{v\ge0}\{av-G_\lambda(v)\},\qquad
 A_\lambda=\min\{\lambda,1,2G_\lambda(6\gamma_\lambda/7)\}.
\]
The interval of slopes is nontrivial. Indeed, for every \(\eta>0\) there exists \(\lambda_0>0\) such that
\begin{equation}\label{eq:uniform-soft}
 P_{\lambda_0}(u)\ge(\rho(u)-\eta)u^2
 \qquad(0<u<1/4).
\end{equation}
Apply the uniform convergence in Theorem~\ref{thm:continuous} on a compact interval \([u_0,6u_0]\subset(0,1/4)\), then use the scaling of \(P_{\lambda_0}\) and \(\rho\). Take \(\eta<\min\rho\). Since \(G_{\lambda_0}\ge P_{\lambda_0}\) and \(G_\lambda\ge\min\{1,\lambda/\lambda_0\}G_{\lambda_0}\) by the nonnegative deficit, \(A_\lambda>0\) for every \(\lambda>0\).

\begin{prop}\label{prop:conjugate-scale}
For \(0\le a\le A_\lambda\) and every integer \(j\ge0\),
\begin{equation}\label{eq:conjugate-scale}
 B_\lambda(a6^{-j})=36^{-j}B_\lambda(a).
\end{equation}
For any \(b'\ge0\) one has
\begin{equation}\label{eq:conjugate-limit}
 B_\lambda(a)\le b'
 \quad\Longleftrightarrow\quad
 au-b'\le P_\lambda(u)\text{ for every }0<u<1/4.
\end{equation}
\end{prop}
\begin{proof}
In the balanced substitution with six identical children, a cross pair has normalized codegree \(1/3\). The deficit is divided by 36, and for \(0\le v\le2\) the shortfall at \(v/6\) is the child shortfall at \(v\) divided by 36. Hence \(36G(v/6)\le G(v)\) on this range. In particular \(G(0)=0\).

Put \(b=B_\lambda(a)\). For \(v\ge1/2\), Jensen's inequality gives \(G(v)\ge3\lambda(v-\pi_0)\ge av\). For \(6\gamma/7\le v\le1/2\), monotonicity gives \(G(v)\ge a/2\ge av\). Thus
\[
 0\le b\le6a\gamma/7\le1/2.
\]
Restricting the supremum to \(v\le1/2\) and using the balanced substitution gives \(b\le36B_\lambda(a/6)\). Lemma~\ref{lem:propagate-support} with \(g=\gamma\) yields \(G(v)\ge av/6-b/36\) up to \(7\gamma\). For \(v\ge\gamma\) the same inequality follows from the original line. This proves the opposite bound and hence \eqref{eq:conjugate-scale} by iteration.

For the forward implication in \eqref{eq:conjugate-limit}, evaluate the line of slope \(a6^{-j}\) at \(u6^{-j}\) and pass to the limit. Conversely, \(P_\lambda(u)\le G(u)\) on \((0,1/4)\), and \(G(v)\ge av\) for \(v\ge1/4\) by the estimates above. The endpoint zero follows from \(b'\ge0\).
\end{proof}

There is also rigidity at contact. Since \(b=B_\lambda(a)\le1/2\) for \(0\le a\le A_\lambda\), the last coefficient in \eqref{eq:support-expansion} is at least \(1/12\). For any split satisfying \eqref{eq:support-split},
\[
 \sum_i(x_i-1/6)^2
 \le12\bigl(G(v)-av/6+B_\lambda(a/6)\bigr).
\]
Thus for \(0<v<\gamma\), equality with the finer line forces an equal split. Substitution in \eqref{eq:support-split} gives \(G(6v)=6av-b\), and the reverse implication follows from balanced substitution and \eqref{eq:conjugate-scale}.

\subsection{Sampling at a displaced threshold}

Let \(m\ge6\) be an integer. Draw \(m\) independent uniform vertices of \(H\) with replacement. On the \(m\) positions form \(F\) by declaring a triple to be an edge exactly when its images form an edge. If four positions have three distinct images, at most two triples can be edges. The other cases are immediate, so \(F\) is \(\K\)-free. Counting ordered triples of distinct positions gives
\begin{equation}\label{eq:shift-gap}
 \EE\delta_F=\delta_H+(3/m-2/m^2)p_H\le\delta_H+\frac{6}{7m}.
\end{equation}
For \(v>0\) and \(d>1\) we claim
\begin{equation}\label{eq:shift-h}
 \EE h_F(v-v/d)\le h_H(v)+\frac{v+d/4}{m}.
\end{equation}
Fix the images \(x,y\) of two distinct positions and set \(w=W_H(x,y)\). The normalized codegree \(X\) of these positions has distribution \(\mathrm{Bin}(m-2,w)/m\), also when \(x=y\). Its conditional second moment about \(w\) is
\[
 \EE[(w-X)^2\mid x,y]
 =\frac{(m-2)w+(6-m)w^2}{m^2}\le\frac{w}{m}.
\]
Write \(z=v/d\) and \(C=z+(w-v)_+\), so \(w\le dC\). Pointwise,
\[
 (v-z-X)_+-(v-w)_+\le\frac{(w-X)^2}{4C}.
\]
Indeed, if the first positive part is nonzero, the left side is \(w-X-C\) and the claim follows by squaring \(w-X-2C\). Otherwise it is immediate. The conditional mean error is at most \(d/(4m)\). The diagonal positions contribute at most \(v/m\), proving \eqref{eq:shift-h}.

For \(0<a\le\lambda\) and \(b\ge0\), consider the single-order test
\begin{equation}\label{eq:order-test}
 3\lambda I_F\bigl(a/(3\lambda)\bigr)\le\delta_F+b
 \qquad\text{for every \(\K\)-free \(F\) of order \(m\)}.
\end{equation}
Finite lower-tail duality makes this equivalent to \(S_{\lambda,F}(v)\ge av-b\) for all such \(F\) and all \(v\ge0\). In particular \(B_\lambda(a)\le b\) implies \eqref{eq:order-test} at every order. In the other direction, \eqref{eq:order-test} at just one order \(m\ge6\) gives
\begin{equation}\label{eq:conjugate-loss}
 B_\lambda(a)\le b+L(\lambda,a,d,m),\qquad
 L(\lambda,a,d,m)=\frac{6/7+3\lambda/2+3\lambda d/4}{m}+\frac a{2d}.
\end{equation}
For \(0<v\le1/2\), apply the line bound to \(F\) at \(v-v/d\) and take expectations using \eqref{eq:shift-gap} and \eqref{eq:shift-h}. Taking the infimum over \(H\) gives \(G(v)\ge av-b-L\). For larger \(v\) we already have \(G(v)\ge av\). For fixed \(\lambda,a\) the loss can be made arbitrarily small by choosing \(d\) large and then \(m\) large.

\subsection{A criterion for variation}

\begin{thm}\label{thm:direct}
The following statements are equivalent.
\begin{enumerate}
\item The function \(\rho\) is nonconstant.
\item There exist \(0<s,t<1/4\), \(\lambda>0\), \(0<a\le A_\lambda\), \(b\ge0\), \(d>1\) and an integer \(m\ge6\) such that \eqref{eq:order-test} holds and
\[
 \rho(s)t^2+b+L(\lambda,a,d,m)<at.
\]
\item There exist \(\lambda,r>0\), \(0<s<1/4\), \(0<t\le6\gamma_\lambda/7\), \(d>1\) and an integer \(m\ge6\) with \(2rt\le\min\{\lambda,1\}\) such that
\begin{align}
 3\lambda I_F\left(\frac{2rt}{3\lambda}\right)&\le\delta_F+rt^2
 \quad\text{for every \(\K\)-free \(F\) of order \(m\)},\label{eq:direct-order}\\
 \frac{\Dm(s)}{s^2}+\frac{L(\lambda,2rt,d,m)}{t^2}&<r.\label{eq:direct-margin}
\end{align}
\end{enumerate}
\end{thm}

The third condition uses a hard constraint at a fixed argument \(s\). Thus an upper bound on the deficit from a sequence of constructions at this \(s\) suffices in \eqref{eq:direct-margin}. The condition still requires an admissible recursion cutoff.

\begin{proof}
Assume the second condition. By \eqref{eq:conjugate-loss} and \eqref{eq:conjugate-limit},
\(\rho(t)t^2\ge P_\lambda(t)\ge at-b-L>\rho(s)t^2\).

Now assume the third condition. Set \(a=2rt\), \(L=L(\lambda,a,d,m)\) and \(b'=rt^2+L\). By \eqref{eq:conjugate-loss}, \(G_\lambda(v)\ge av-b'\). Since \(\Dm(s)\ge0\), \eqref{eq:direct-margin} gives \(b'\le at\). In particular \(b'\le9/16\) and \(7b'\le6a\gamma_\lambda\). Lemma~\ref{lem:propagate-support} and \(\rho(s)s^2\le\Dm(s)\) from Lemma~\ref{lem:glue} and Theorem~\ref{thm:profile} give
\[
 \rho(t)\ge\frac{at-b'}{t^2}
 =r-\frac{L}{t^2}>\frac{\Dm(s)}{s^2}\ge\rho(s).
\]

For necessity choose \(s,t\in(0,1/4)\) with \(\alpha=\rho(s)=\min\rho<\rho(t)\). The positive minimum exists by continuity and multiplicative periodicity. We first show that for some \(\eta>0\), setting \(r=\alpha+\eta\) gives
\begin{equation}\label{eq:raised-line}
 2rtu-rt^2\le(\rho(u)-\eta)u^2\qquad(u>0).
\end{equation}
Choose \(0<c\le1/2\) so that \(\abs{u-t}<cu\) implies \(\rho(u)\ge(\rho(t)+\alpha)/2\). This is possible since then \(u<2t\) and \(\abs{u-t}<2ct\). Take
\[
 0<\eta\le\min\{(\rho(t)-\alpha)/4,\alpha c^2/2\}.
\]
In this neighborhood \(r\le\rho(u)-\eta\) and \(2tu-t^2\le u^2\). Elsewhere \(r(u-t)^2\ge2\eta u^2\), which proves \eqref{eq:raised-line} by writing its left side as \(ru^2-r(u-t)^2\).

Choose \(\lambda\) by \eqref{eq:uniform-soft} for this \(\eta\). We may replace \(t\) by \(t6^{-j}\) for any \(j\ge0\) in \eqref{eq:raised-line}, by applying it at \(6^ju\) and dividing by \(36^j\). Choose \(j\) so that the new \(t\) satisfies both \(2rt\le A_\lambda\) and \(t\le6\gamma_\lambda/7\). With \(a=2rt\) and \(b=rt^2\), \eqref{eq:conjugate-limit} gives \(B_\lambda(a)\le b\). Consequently \eqref{eq:order-test} holds at every order. Choosing \(d\) and then \(m\) to make \(L<\eta t^2\) proves the second condition.

Finally replace \(s\) by \(s6^{-i}\) for \(i\) large enough that the new \(\Dm(s)/s^2\) is less than \(r\). This is possible by Theorem~\ref{thm:profile}, independently of the earlier choice of \(j\). We still have \eqref{eq:direct-order} at every order, so we may choose \(d,m\) afresh to obtain \eqref{eq:direct-margin}.
\end{proof}

\subsection{One scale for the two prescribed phases}

For \(\lambda=1/4\) we can improve the dependence of the required order on the scale \(q\) by applying \eqref{eq:shift-h} only for \(v=O(q)\). This keeps the loss from the shift proportional to \(q^2\) for a fixed value of \(d\).

\begin{thm}\label{thm:one-order}
Fix any \(q=6^{-j}\in\mathcal Q\) with \(19q/56\le\gamma_{1/4}\) and any integer \(m\ge6\) with \(mq^2\ge110000\). If every \(\K\)-free \(F\) of order \(m\) with \(p_F>p_\ast\) satisfies
\[
 I_F(8q/9)\le\tfrac43\delta_F+\tfrac{16}{63}q^2,
\]
then
\[
 \rho(2/21)\ge\frac{55}{96}=\frac47+\frac1{672}>\rho(1/24).
\]
\end{thm}
\begin{proof}
Set \(g=19q/56\), take \(0<v\le7g=19q/8<1/3\), and put \(d=960\). Sample \(F\) from an arbitrary finite \(\K\)-free \(H\) as above. Theorem~\ref{thm:cap} covers the remaining systems with \(p_F\le p_\ast\). Hence \eqref{eq:finite-test} holds for this \(q\) on every sample. By duality and \eqref{eq:shift-gap}--\eqref{eq:shift-h},
\[
 \ell_q(v-v/d)\le\EE S_{1/4,F}(v-v/d)
 \le S_{1/4,H}(v)+\frac{5071}{28m}.
\]
The loss relative to \(\ell_q(v)\) is at most
\[
 \frac{2qv}{3d}+\frac{5071}{28m}
 \le\left(\frac{19}{12\cdot960}+\frac{5071}{28\cdot110000}\right)q^2
 =\frac{33221}{10080000}q^2<\frac{q^2}{294}.
\]
Taking the infimum over \(H\) gives \(G_{1/4}(v)\ge av-b\) on \((0,7g]\), with \(a=2q/3\) and \(b=19q^2/98\). Here \(7b=6ag\). Apply Lemma~\ref{lem:propagate-support} at \(t=4q/7=(2/21)6^{1-j}\). Since \(\gamma_{1/4}<1/144\) forces \(j\ge3\), we have
\[
 \rho(2/21)=\rho(t)\ge\frac{at-b}{t^2}=\frac{55}{96}.
\]
The bound at \(1/24\) was proved in Section~\ref{sec:limits}.
\end{proof}

A second comparison illustrates how to supply the hard deficit in \eqref{eq:direct-margin}. Take \(s=333/8000<1/24\). For \(6\mid n\), use the balanced \(J\)-template and the cyclic triangles of independent random tournaments inside its six parts. The resulting system is \(\K\)-free. Cross pairs have codegree \(n/3\), and each pair within a part has codegree distributed as \(\mathrm{Bin}(n/6-2,1/4)\). With probability tending to one all the latter codegrees are \(n/24+o(n)\) uniformly by a Chernoff bound and a union bound. In particular they exceed \(s(n-2)\), and averaging gives limiting density \(5/18+1/144\). Therefore
\[
 \frac{\Dm(s)}{s^2}\le\frac{1}{1008s^2}<\frac{55}{96}.
\]
The high-phase inequality in Theorem~\ref{thm:one-order} remains to be proved. Even \(j=3\) would require \(m\ge110000\cdot36^3=5\,132\,160\,000\) under this sufficient condition. The reduction is most useful if the finite inequality can be controlled uniformly in the order.

\secname{Scope and verification}

\step{Dependence of the lower bound on stability}
The left side of \eqref{eq:tail} alone admits the explicit multiplier
\(C_{\rm low}=\max\{120,1/a\}\) in terms of the deletion parameter in Proposition~\ref{prop:split}. To check this, use the deletion chosen in its proof. When \(n>s\), a deletion satisfies
\[
 E(H)-E(H-v)\ge -d_H(v)-(6/7)s^2\ge -n^2,
 \qquad E(H)=T_s(H)-F_s(n).
\]
At a split \eqref{eq:jensen} and the expansion of \(Q\) bound the negative error by
\[
 3(M+B)+(3n/7+5\max_i|u_i|)S
 \ \le\ 120\left(\frac{M+B}{40}+\frac{nS}{8}\right).
\]
The terminal error \(3D\) is nonnegative. Thus one may take
\(\kappa=(9/7)\min\{1/120,a\}\).

The parameter \(a\) depends on a qualitative stability threshold. The proof does not evaluate it. Determining the sharp coefficient, or showing that different geometric sequences have different coefficients, requires further information. The result concerns the small-codegree end of \cite[Problem 6.5]{FR}.

\step{Finite checks}The verification archive includes independent Python programs for the following counts. The local calculation scans all \(2^{15}\) graphs on six labels. The legal counts by size \(0,\ldots,5\) are \(1,15,75,135,60,6\), with maximum scores in units of \(1/168\) equal to \(144,312,480,694,862,864\). The orientation calculation scans \(6^4\,2^6=82\,944\) assignments of labels and directions on four vertices. The counts with zero, one and two edges are \(41\,904\), \(24\,480\) and \(16\,560\). It also computes all 72 conditional pair polynomials and checks the coefficient inequality using rational arithmetic. The limiting and stability arguments are mathematical proofs in the text. The additional finite check in the supplement verifies 1,630 mixed local states in Section~\ref{sec:continuity} and 195,048 matching exclusions in a tree of depth three. None of these checks formally verifies the asymptotic arguments or the external inputs.

\step{Certificates and formalization}
The finite arithmetic in the proof of Theorem~\ref{thm:cap} and Proposition~\ref{prop:six-obstruction} is checked with integers and rational numbers. The independent link calculation in Appendix~\ref{sec:middle} uses integer dynamic programming. We cite the original identity of~\cite{FR} and use the published coefficient data~\cite{data}.

The Lean~4 project treats the finite selection identity, the balanced substitution, sampling with replacement, propagation of supporting lines, and the implications in Theorems~\ref{thm:direct} and~\ref{thm:one-order}. Its hypotheses include the relevant extremal, recursion and limit statements. In particular, \texttt{SevenInput} records the imported moment bound and the four inequalities checked separately in the proof of Theorem~\ref{thm:cap}. The Lean kernel does not run the Python calculations. The asymptotic arguments and the proof of the gap in Appendix~\ref{sec:middle} are given in the text. The project is a partial formalization.

\step{Availability}
The preprint, its source, the Lean project, exact certificate data and reproduction instructions are associated with the Zenodo record
\href{https://doi.org/10.5281/zenodo.25293438}{\texttt{10.5281/zenodo.25293438}}.

\step{Use of AI}
The author used ChatGPT and Codex (OpenAI) to explore proof strategies, develop and check mathematical arguments, prepare the manuscript, and write and run verification programs, including Lean proofs.

\appendix

\secname{A gap for minimal counterexamples}\label{sec:middle}

There is a second way to limit the search for counterexamples. It uses the stability theorem and a finite calculation on links. The scale restriction obtained here depends on a qualitative gap, whereas Theorem~\ref{thm:one-order} uses a recursion cutoff.

For \(0<\theta\le1\) consider the assertion
\begin{equation}\label{eq:gap-target}
 S_{1/4,H}(v)\ \ge\ \Psi_\theta(v)
 :=\frac{9\theta}{8}\sup_{q\in\mathcal Q}\ell_q(v)
 =\frac{3\theta}{2} F_v(1)\qquad(v>0).
\end{equation}
Call a nonempty \(\K\)-free system an induced-minimal counterexample if the inequality fails at some \(v\) but holds at every positive threshold on every nonempty proper induced subsystem. We will use \(\theta=8/9\) for the original test and \(\theta=7/8\) for a relaxation. Decimal constants in this section are exact.

\begin{thm}\label{thm:induced-gap}
For each fixed \(0<\theta\le1\) there is an \(\varepsilon>0\) such that every induced-minimal counterexample to \eqref{eq:gap-target} satisfies \(\delta_H\ge\varepsilon\).
\end{thm}

\subsection{Assigning a class to a vertex of arbitrary degree}
Suppose to the contrary that we have a sequence of such counterexamples with \(\delta_H\to0\). By \eqref{eq:D}, \(n\to\infty\). Put \(m=n/6\). By the stability theorem of \cite{BLPV}, we can start with classes \(X_i\) of sizes \(m+o(m)\) such that the whole system is within \(o(m^3)\) edits of the balanced iterated template.

All but \(o(m)\) vertices \(y\) of each \(X_i\) have internal links of independence number at most \((2/5+o(1))m\). Indeed, discard vertices whose incident edit counts exceed a common \(o(m^2)\) threshold chosen by averaging. For each remaining \(y\) apply the independent-set argument of Lemma~\ref{lem:local} recursively to any fixed depth \(b\) inside its class. At each level at most two siblings contribute positive limiting proportions, by the 5-cycle condition. The resulting relative bound is \(2\sum_{j=1}^b6^{-j}+6^{-b}+o(1)\). Let \(b\) grow after taking the upper limit. We call the remaining vertices typical.

Remove an arbitrary vertex \(u\) from the classes for the following calculation. Write \(L=L_H(u)\). In units of \(m^2\) let \(E\) count edges of \(L\) between distinct classes, \(D_r\) those meeting \(X_r\) among these, and \(I_i\) edges within \(X_i\). Draw one independent uniform vertex from each class and let \(R\) be their labeled graph in \(L\). Write \(p_h=\PP(R=C_h)\) and \(p_{\max}=\max_h p_h\), using the link types from Section~\ref{sec:local}.

\begin{lemma}\label{lem:assign}
Uniformly over \(u\), some class \(r\) satisfies
\begin{equation}\label{eq:assign}
 E+0.26D_r+1.26\sum_{i\ne r}I_i
 \ \le\ 5-(1-p_{\max})/160+o(1).
\end{equation}
\end{lemma}
\begin{proof}
Work along an arbitrary sequence of vertices and pass to subsequences on which all the bounded statistics below have limits. This gives uniformity by considering a worst vertex. By the twin argument of Lemma~\ref{lem:local}, \(I_i\le1/7+o(1)\), since each internal system has \(m^3/21+o(m^3)\) edges. In \(L[X_i]\) delete edges incident with atypical vertices, at cost \(o(m^2)\). The remaining maximum degree is at most \(M=(2/5+o(1))m\), as the neighbors of \(y\) in this graph are independent in the internal link of \(y\).

Independently in each class draw a uniform representative, then follow each incident retained edge with probability \(1/M\), staying put with the remaining probability. Both marginals are uniform by symmetry of the transition matrix. Write \(t_i\in\{1,2\}\) for the number of distinct representatives. Class \(i\) is active if \(t_i=2\), with probability \(5I_i+o(1)\). Selecting independently and uniformly from the distinct representatives of each class recovers the law defining \(R\).

With probability \(1-o(1)\) every template triple on the sampled vertices is present. This follows by a union bound over the choices of three classes and one of two sample positions in each, before conditioning on activation. Keep only interclass edges of \(L\) among the sampled vertices. No vertex can see both representatives of an active class, by triangle-freeness of \(L\). For a vertex of label \(i\) the neighboring labels are independent on the 5-cycle of \(C_i\), by the four-vertex condition. Thus degrees are at most two. Each component is a path, possibly trivial, or a cycle of length at least four. Three consecutive labels are distinct and form a nonedge of \(J\).

\step{A finite component calculation}
On this event give an edge joining labels \(i,j\) weight \(1/(t_it_j)\). Write \(E'\) for the total weight, \(D'_r\) for the weight meeting label \(r\), and \(U_h\) for the conditional probability of \(C_h\) on the final transversal. Put
\[
 k=\sum_i(t_i-1),\qquad s_r=k-(t_r-1),\qquad
 U=\sum_h U_h,\qquad Y_r=E'+0.26D'_r+0.252s_r.
\]
A five-cycle uses distinct labels and equals the nontrivial part of some \(C_h\) by the path argument of Lemma~\ref{lem:score}. Such a cycle on a transversal must be a component since its vertices have full degree. Conversely, choosing that component leaves the sixth representative isolated on the transversal. Its contribution to \(U_h\) is \(\prod_{i\ne h}t_i^{-1}\), and these events are disjoint. Thus the terms depending on the sampled graph are additive over components.

The following two bounds hold for every admissible sample:
\begin{align}
 \tfrac16\sum_r Y_r&\le143/30+0.88U, \label{eq:dpmean}\\
 Y_r&\le5-0.18(1-U_r)+0.98(U-U_r)
       +0.204\,\mathbf 1_{\{s_r=2\}}(1-U_r). \label{eq:dpr}
\end{align}
Here are full details of the finite verification, implemented in \texttt{link\_dp.py}. Generate all nonempty words on six labels with adjacent letters different, each label used at most twice, and every consecutive triple distinct and outside \(J\). Include each as a path and additionally as a cycle if its length is at least four and both wraparound triples satisfy the same condition. There are \(7\,296\) entries before identifying equal label counts, edge multisets and five-cycle types, and \(2\,729\) after this identification.

Fix \(t=(t_i)\) and put \(b_r=\mathbf 1_{\{s_r=2\}}\). Use the following scores, one at a time:
\[
 6520E'-5280U,\qquad
 16000E'+4160D'_r-15680U+(12800+3264b_r)U_r.
\]
For each nonzero count vector \(a\le t\) take the largest score \(g(a)\) of a component with counts \(a\), omitting unavailable vectors. Compute \(f(0)=0\) and
\[
 f(z)=\max_{0\ne a\le z}\{f(z-a)+g(a)\}\qquad (0\ne z\le t).
\]
The first score gives maxima of \(f(t)+1260k\) for \(k=0,\ldots,6\) equal to
\[
 (27320,28580,28600,26910,27860,25860,27120).
\]
For the second score the minimum of \(80000-f(t)-4032s_r-2880+3264b_r\) over all \(64\) choices of \(t\) and six choices of \(r\) is zero. These are precisely the two required inequalities after clearing denominators. Allowing all component combinations can only enlarge the maxima.

\step{Type probabilities}
In the rest of the proof of the lemma we use limiting probabilities and expectations. The discarded samples have bounded scores and vanishing probability. We have
\(\EE Y_r=E+0.26D_r+1.26\sum_{i\ne r}I_i\) in the limit.

Choose \(\xi\downarrow0\) slowly enough that the number of missing template triples is \(o(\xi^2m^3)\). For \(y\in X_i\), call a different class heavy if \(y\) has at least \(\xi m\) neighbors in it in \(L\). Except for \(o(m)\) vertices these labels form an independent set on the cycle of \(C_i\), since an adjacent heavy pair forces at least \(\xi^2m^2\) missing triples through \(y\). Edges to nonheavy classes contribute only \(o(m^2)\) incidences. Let \(r_{ih}\) be the limiting fraction in \(X_i\) with heavy set exactly \(N_{C_h}(i)\), where \(i\ne h\). The five possible sets are distinct. Whenever a transversal has type \(C_h\), its representatives at \(i\ne h\) must have these heavy sets, apart from events of vanishing probability. Independence of representatives and the arithmetic--geometric mean inequality yield
\[
 p_h\le\prod_{i\ne h}r_{ih},\qquad
 \sum_{h\ne i} r_{ih}\le1,\qquad \sum_h p_h^{1/5}\le6/5.
\]
Put \(a=p_{\max}^{1/5}\), \(p=\sum_h p_h\). If \(a\le3/5\), then \(p\le6a^4/5\). If \(3/5\le a\le3/4\), then \(p\le a^5+(6/5-a)^5\). Both bounds are at most \((3/4)^5+(9/20)^5\) on the indicated intervals. Averaging \eqref{eq:dpmean} now proves \eqref{eq:assign} for some \(r\).

Otherwise choose \(r\) with \(p_r=a^5\). We have
\(p-p_r\le0.028(1-p_r)\). For \(3/4\le a\le9/10\), bound the numerator by \((6/5-a)^5\) and compare the endpoints separately on \([3/4,4/5]\) and \([4/5,9/10]\), using the left endpoint for the numerator and the right endpoint for the denominator. For \(a\ge9/10\), put \(w=p_r^{1/4}\ge7/8\). For \(h\ne r\),
\[
 p_h\le\prod_{i\ne h,r}(1-r_{ir})\le(1-w)^4,
\]
since \(\prod_{i\ne h,r}r_{ir}\ge p_r\). Now \(5(1-w)^4\le0.028(1-w^4)\).

Let \(s=s_r\) and \(B=\EE[\mathbf 1_{\{s=2\}}(1-U_r)]\). When \(s\ge1\), \(U_r\le1/2\). A single contributing cycle has probability \(2^{-s}\), and two such cycles require all five classes outside \(r\) to be active. For independent Bernoulli parameters in \([0,5/7]\), we have
\(\PP(s\ge1,\ s\ne2)\ge(4/5)\PP(s=2)\). The difference is affine separately in each parameter, so it suffices to substitute the six laws \(\mathrm{Bin}(j,5/7)\), \(0\le j\le5\). Consequently
\(1-p_r\ge B+0.4\,\PP(s=2)\ge1.4B\).
Taking expectations in \eqref{eq:dpr} proves \eqref{eq:assign}, as
\(0.18-0.98\cdot0.028-0.204\cdot5/7>1/160\).
\end{proof}

\subsection{Paying for the wrong triples}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:induced-gap}]
Set \(\eta=10^{-9}\). Put \(u\) in the exceptional set \(X\) if \(1-p_{\max}\ge\eta\) for its link. Assign exceptional vertices using Lemma~\ref{lem:assign} and the rest by their most likely types. For all but \(o(m)\) vertices the original type has probability \(1-o(1)\), by counting incident edits and sampling a transversal. Thus both \(X\) and the set of moved vertices have size \(o(m)\). Write \(V_i\) for the final classes and \(H_i=H[V_i]\).

Give each missing template triple weight \(1\), each extra edge on three classes weight \(-1\), and each extra edge on two classes weight \(-5/4\). For \(u\in X\) assigned to \(r\), the sum through \(u\) with the other two vertices outside \(X\), divided by \(m^2\), is
\[
 5-E-\tfrac14 D_r-\tfrac54\sum_{i\ne r} I_i+o(1).
\]
Indeed there are \((5+o(1))m^2\) prescribed edges, each edge in \(D_r\) uses two classes, and an edge counted by \(I_i\) uses two classes exactly when \(i\ne r\). Reassignments and the exclusion of other exceptional vertices cost \(o(m^2)\) per vertex. By \eqref{eq:assign} the displayed expression is at least \(\eta/320\) for all sufficiently large \(m\). Triples containing two or more members of \(X\) cost at most \(O(|X|^2m)\). Hence all triples meeting \(X\) have nonnegative total weight.

\step{Surplus inside the classes}
Call a vertex bad if its link inside its final class has independence number greater than \(0.76m\). There are \(o(m)\) such vertices, since an internal independent set changes in maximum size by at most the number of moved vertices for a vertex retaining its label. Every bad vertex \(x\) has internal degree at most \((0.096+o(1))m^2\). In fact its internal link has a vertex cover of size at most \((0.24+o(1))m\). For a typical unmoved vertex \(y\) of the cover, the common completions of \(x,y\) form an independent set in the internal link of \(y\), hence contribute at most \((0.4+o(1))m\) edges. The other cover vertices account for \(o(m^2)\) edges.

Fix a violating threshold \(v\) and put \(s=nv\). On any induced subsystem \(A\) of order \(k\ge1\) let
\[
 R_s(A)=D(A)+\tfrac14\bigl(T_s(A)-\theta F_s(k)\bigr)
 =\frac{k^3}{6}\bigl(S_{1/4,A}(s/k)-\Psi_\theta(s/k)\bigr).
\]
For \(s/k\ge1/3\), \(T_s(A)\ge sk^2/2-3e(A)=F_s(k)+3D(A)\), so \(R_s(A)\ge7D(A)/4\). In particular \(v<1/3\).

Put \(z=m^2\) times the total number of bad vertices. We claim
\begin{equation}\label{eq:bad-surplus}
 \sum_i R_s(H_i)\ge z/300 .
\end{equation}
Delete the bad vertices of each \(H_i\) successively. The current order is \(k=m+o(m)\) throughout, and each deleted vertex has degree \(d\le0.097 k^2\). The drop in \(D\) is \((3k^2-3k+1)/21-d\ge0.04k^2\). If initially \(s/|V_i|\ge1/3\), this suffices by the preceding bound and nonnegativity of the final deficit. Otherwise \(s/k\le0.34\) during deletion. The increase in \(T_s\) is at most \(d\), as each edge through the deleted vertex loses one completion of a surviving pair. The drop in \(\theta F_s(k)/4\) is at most \(7s^2/48\), by maximizing the derivative \(s^2(w-3w^2/7)/4\) of a branch in \eqref{eq:closed}, with \(w=kq/s\). Consequently the decrease in \(R_s\) is at least
\[
 (3k^2-3k+1)/21-5d/4-7s^2/48\ \ge\ k^2/250\qquad(k\ge1000).
\]
The final nonempty proper subsystem has nonnegative surplus by minimality. Summing and using \(k/m\to1\) uniformly proves \eqref{eq:bad-surplus}.

\step{Triples outside \(X\)}
All missing counts in this step omit \(X\). For each remaining vertex at most \(10^{-7}m^2\) incident template triples are missing, since each of the five prescribed label pairs had failure probability at most \(\eta\) before the moves. Let \(M\) be the total missing count. Mark a split pair when at least \(0.03m\) of its template completions are missing. The maximum marked degree is at most \(2\cdot10^{-7}m/0.03\), and there are at most \(3M/(0.03m)\) marked pairs. Hence the number \(W_0\) of triples with two or more marks is at most \(M/1500\) by summing pairs of incident marks.

The missing-completion argument of \cite[Lemma~7.2]{JPY}, as in Section~\ref{sec:split}, applies after removing \(X\), since each remaining class has size \(m+o(m)\). Any extra edge on three classes has at least two marked pairs. Any extra edge on two classes outside the \(W_0\) triples has one marked pair with at least \(1.96m\) missing completions. If neither endpoint of this pair is bad, the pair accounts for at most \(1.52m\) extra edges, since each of the two possible sets of partners is independent in the corresponding internal link. Denoting the number of these edges by \(E_0\), summing the missing counts over their marked pairs gives
\[
 196 E_0\le152(M+2W_0).
\]
Here each missing triple contributes at most once except for two possible extra counts among the \(W_0\) triples. Marks touching a bad endpoint account for at most \(z/50000\) edges by the marked degree bound and the trivial bound \((2+o(1))m\) on partners per pair. Thus
\[
 \tfrac54(W_0+E_0+z/50000)\le M+z/300.
\]
In particular the total weight of triples outside \(X\) is at least \(-z/300\).

\step{Combining the counts}
Write \(M_*,E_3,E_2\) for the missing count and the extra edge counts on three and two classes, now including all vertices. Write \(n_i=|V_i|\), \(S=\sum_i(n_i-n/6)^2\). The size expansion in Proposition~\ref{prop:split} gives
\[
 D(H)-\sum_iD(H_i)\ge M_*-E_3-E_2+nS/8 .
\]
Since \(v<1/3\), equations \eqref{eq:rec} and \eqref{eq:jensen} imply \(\sum_i F_s(n_i)-F_s(n)\ge-3nS/7\). Also \(T_s(H)\ge\sum_i T_s(H_i)-E_2\), since only an extra edge on two classes can lower an internal penalty and it does so by at most one. As \(1/8>3\theta/28\), we obtain
\[
 R_s(H)\ge\sum_i R_s(H_i)+M_*-E_3-\tfrac54 E_2\ge0
\]
by \eqref{eq:bad-surplus} and the two weight estimates. This contradicts the choice of \(v\).
\end{proof}

\subsection{Restricting the densities and the orders}
Choose one \(\varepsilon>0\) valid in Theorem~\ref{thm:induced-gap} for both \(8/9\) and \(7/8\), by taking the smaller of the two gaps.

\begin{cor}\label{cor:middle-band}
Condition \eqref{eq:targettest} is equivalent to requiring \eqref{eq:finite-test} only for finite \(\K\)-free systems and scales satisfying
\[
 p_\ast<p_H\le 2/7-\varepsilon,\qquad
 q=6^{-j},\quad j\ge1,\qquad \varepsilon<8q^2/7 .
\]
\end{cor}
\begin{proof}
If \eqref{eq:targettest} holds, the propagation argument in Proposition~\ref{prop:test} gives the bound at all sufficiently small positive arguments. Iterating the balanced substitution \(36G_{1/4}(v/6)\le G_{1/4}(v)\) and using \(\ell_{q/6}(v/6)=\ell_q(v)/36\) recovers each required line up to \(v=1/3\). Larger arguments follow from the bound on \(R_s\) at \(s/k\ge1/3\). Duality gives necessity.

Conversely, any failure of \eqref{eq:targettest} gives a finite violation of \eqref{eq:gap-target} at \(\theta=8/9\). Take one of smallest order. Theorem~\ref{thm:cap} and Theorem~\ref{thm:induced-gap} give the stated density range. At a violating \(v<1/3\) the maximizing scale satisfies \(q\le1/6\) and \(q/3\le v\le 2q\). Thus \(\varepsilon\le\delta_H<\ell_q(v)\le8q^2/7\), and the corresponding tail inequality fails.
\end{proof}

\begin{cor}\label{cor:fixed-band}
Choose one integer \(m\ge6\) with \(m\varepsilon\ge21308\). Suppose \eqref{eq:finite-test} holds on all \(\K\)-free \(F\) of this order with \(p_F>p_\ast\), for every \(q=6^{-j}\) with \(j\ge1\) and \(\varepsilon<9q^2/8\). Then
\[
 \rho(2/21)\ge147/256>4/7\ge\rho(1/24).
\]
\end{cor}
\begin{proof}
If \eqref{eq:gap-target} fails at \(\theta=7/8\), take a smallest counterexample. Its maximizing scale at a violating \(v\) satisfies \(q/3\le v\le 2q\), \(v<1/3\) and
\[
 \varepsilon\le\delta_H<(63/64)\ell_q(v)\le9q^2/8.
\]
Use \eqref{eq:shift-gap} and \eqref{eq:shift-h} with \(d=896\) to obtain a sample \(F\) with
\[
 S_{1/4,F}(v-v/d)\le S_{1/4,H}(v)+
 \frac{6/7+1/4+3d/16}{m}
 \le S_{1/4,H}(v)+\varepsilon/126 .
\]
As \(q\le3v\), \(\ell_q(v-v/d)\ge(127/128)\ell_q(v)\), while \(\varepsilon/126<\ell_q(v)/128\). This contradicts the assumed test or Theorem~\ref{thm:cap}. Evaluating the resulting global inequality at \(v=(2/21)6^{-j}\) gives the stated coefficient \((63/64)(7/12)\).
\end{proof}

Two alternative tests use the full mass \(q\) in place of \(8q/9\). Fix one row of the table
\[
\begin{array}{ccccc}
 C & p_{\min} & \text{lower bound on }m\varepsilon & d & c=3C/4\\
 \hline
 4/3 & 7/27 & 396 &126&1\\
 17/18 & 1/4 & 44 &63&17/24
\end{array}
\]
and suppose that at one order \(m\ge6\) meeting that bound,
\(I_F(q)\le C\delta_F+2q^2/7\) for every \(\K\)-free \(F\) with \(p_F>p_{\min}\) and every \(q=6^{-j}\), \(j\ge1\), \(\varepsilon<8q^2/7\). Either row implies \(\rho(2/21)\ge7/12\).

Indeed, for lower densities use \(I_F(q)\le q p_F\) and
\(\pi_0 q(1-q)/(C+q)\le\pi_0-p_{\min}\), by maximizing on \([0,1/6]\). In a smallest violation at \(\theta=8/9\), take \(q,v\) as in Corollary~\ref{cor:middle-band} and set \(u=v-v/d\). By duality on the sample,
\[
 (9/8)\ell_q(u)\le c\delta_F+\tfrac34 h_F(u).
\]
The expected right side is bounded by
\(S_{1/4,H}(v)-(1-c)\delta_H+(6c/7+1/4+3d/16)/m\).
For the first row the error term is at most \(\varepsilon/16\) and the left side is at least \((17/16)\ell_q(v)\) by \(q\le3v\). For the second row the error is at most \(7\varepsilon/24\) and the left side is at least \(\ell_q(v)\). Both contradict \(\varepsilon\le\delta_H\le S_{1/4,H}(v)<\ell_q(v)\). Proposition~\ref{prop:test} now applies.

These are sufficient tests at a single order. The size bound is inversely proportional to the qualitative gap, which the proof does not evaluate. The tests on all systems of the indicated orders remain open.

\medskip
\noindent\textbf{Corresponding author}\quad Xidan Song\\
School of Computer Science, Wuhan University\\
\href{mailto:liuqingdamafen@whu.edu.cn}{\texttt{liuqingdamafen@whu.edu.cn}}
\quad\href{https://orcid.org/0000-0003-2612-6296}{ORCID 0000-0003-2612-6296}

\clearpage

\begin{thebibliography}{9}
\bibitem{BLPV} J. Balogh, B. Lidick\'y, F. Pfender and J. Volec.
\emph{The Tur\'an density of \(K_4^-\) is \(2/7\)}.
\href{https://hexagonmath.org/2612.00285v2}{Hexagon 2612.00285v2} (2026).
\bibitem{FR} V. Falgas-Ravry, O. Pikhurko, E. R. Vaughan and J. Volec.
\emph{The codegree threshold of \(K_4^-\)}.
J. Lond. Math. Soc. (2) \textbf{107} (2023), 1660--1691.
\href{https://doi.org/10.1112/jlms.12722}{doi:10.1112/jlms.12722}.
\href{https://arxiv.org/abs/2112.09396}{arXiv:2112.09396}.
\bibitem{FF} P. Frankl and Z. F\"uredi.
\emph{An exact result for 3-graphs}.
Discrete Math. \textbf{50} (1984), 323--328.
\href{https://doi.org/10.1016/0012-365X(84)90058-X}{doi:10.1016/0012-365X(84)90058-X}.
\bibitem{JPY} G. Jeong, S. Park and H. Yang.
\emph{The Tur\'an density of \(K_4^-\)}.
\href{https://hexagonmath.org/2612.01018v1}{Hexagon 2612.01018v1} (2026).
\bibitem{data} V. Falgas-Ravry, O. Pikhurko, E. R. Vaughan and J. Volec.
\emph{Verification files for Lemma 2.8 of The codegree threshold of \(K_4^-\)}.
\url{https://honza.ucw.cz/proj/codeg-k4e/}.
\end{thebibliography}
\end{document}